\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[width=6.14in,height=8.74in,headheight=15pt,headsep=16pt,footskip=27pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,newpxtext,newpxmath,microtype,tikz,booktabs,fancyhdr,enumitem,caption}
\definecolor{ink}{HTML}{193442}
\definecolor{tail}{HTML}{A23625}
\definecolor{bond}{HTML}{B17714}
\definecolor{head}{HTML}{176684}
\usepackage[colorlinks,linkcolor=head,citecolor=head,urlcolor=head,bookmarksnumbered,pdfdisplaydoctitle,
 pdftitle={The bilayer theorem for simple cubic bipole packings}]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Serafim Batzoglou},
 pdfkeywords={bipole packing, biplane conjecture, simple cubic lattice, edge isoperimetry, Lean 4}}
\hypersetup{pdfsubject={An exact contact bound for every finite population on the simple cubic lattice}}
\setlist{topsep=.4em,itemsep=.25em,parsep=0pt,leftmargin=1.8em}
\newtheorem*{mainthm}{Bilayer theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf1}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\fig}[1]{Figure~\ref{fig:#1}}
\newcommand{\widefig}[2]{\begin{figure}[htbp]\centering\csname diagram#1\endcsname\par
\caption{#2}\label{fig:#1}\end{figure}}
\newcommand{\sidefig}[3][.37]{\begin{figure}[htbp]\centering
\begin{minipage}{#1\linewidth}\centering\csname diagram#2\endcsname\end{minipage}\hfill
\begin{minipage}{\dimexpr\linewidth-#1\linewidth-1.2em\relax}
\caption{#3}\label{fig:#2}\end{minipage}\end{figure}}
\newcommand{\step}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\diagramgrow}{%
\begin{tikzpicture}[x=.39cm,y=.39cm]
\foreach \n/\offset in {9/0,11/7,12/14,14/21,16/28}{
  \begin{scope}[shift={(\offset,0)}]
  \draw[gray!25,thin,step=.39cm] (0,0) grid (3,3);
  \foreach \x in {0,1,2}\foreach \y in {0,1,2}\fill[ink] (\x,\y) circle(2pt);
  \foreach \idx/\x/\y in {10/3/0,11/3/1,12/3/2,13/0/3,14/1/3,15/2/3,16/3/3}{
     \ifnum\idx>\n\relax\else\fill[tail] (\x,\y) circle(2pt);\fi}
  \node[below,font=\small] at (1.5,-.45) {$k=\n$};
  \end{scope}}
\end{tikzpicture}}

\newcommand{\diagrampolygon}{%
\begin{tikzpicture}[x=.0063cm,y=.0063cm,font=\small]
 \fill[head!9] (0,0)--(944,0)--(944,232)--(624,552)--(576,576)--cycle;
 \fill[bond!38] (576,576)--(624,552)--(588,588)--cycle;
 \draw[ink,thick] (0,0)--(944,0)--(944,232)--(588,588)--cycle;
 \draw[bond,very thick] (576,576)--(624,552);
 \foreach \p in {(0,0),(944,0),(944,232),(588,588),(576,576),(624,552)}
    \fill[ink] \p circle(1.65pt);
 \node[below] at (0,0) {$(0,0)$};
 \node[below] at (944,0) {$(944,0)$};
 \node[right] at (944,232) {$(944,232)$};
 \draw[ink] (576,576)--(390,575) node[left] {$(576,576)$};
 \node[above] at (588,588) {$(588,588)$};
 \draw[ink] (624,552)--(760,552) node[right] {$(624,552)$};
 \node[text=head] at (610,205) {$w'=v'$};
\end{tikzpicture}}

\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{The bilayer theorem}{title}
{\centering\color{ink}\LARGE\bfseries The bilayer theorem for simple cubic\\[3pt] bipole packings\par}
\begingroup
\centering\color{ink}
\vspace{.8em}
{\large\bfseries Serafim Batzoglou\par}
{\small Independent Researcher \enspace$\cdot$\enspace
\href{mailto:serafim.batzoglou@gmail.com}{\texttt{serafim.batzoglou@gmail.com}}\par}
\vspace{.25em}
{\small Proof discovery, simplification and formalization with Codex (OpenAI)\par}
\vspace{.25em}
{\footnotesize\sffamily\color{head} 15 December 2026\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
\endgroup
\begin{abstract}
A bipole is an oriented edge of the simple cubic lattice. In a packing, all endpoints are distinct. We determine the maximum number of adjacent pairs of tails for every number of bipoles. Two consecutive planes with tail populations differing by at most one always attain the maximum. This proves the contact form of the biplane conjecture of Lauria and Istrail and gives its odd-population analogue. The proof counts pairs of tails whose heads point directly apart and bounds their number using exposed edges in planar sections. An analytic estimate excludes a least counterexample of size at least $40\,000$. Finite recurrences and integer inequalities cover the remaining sizes. A separate Lean formalization proves the same maximum and its attainment.
\end{abstract}

\section{The extremal packing}\label{start}
Two points of $\Z^3$ are neighbors if they differ by a signed coordinate unit vector. A \emph{bipole} is an ordered pair of neighbors, its tail and its head. In a packing no point is used twice. Equivalently, the tail set $A$ has an injection
$h:A\to\Z^3\setminus A$ with $h(p)$ a neighbor of $p$. A \emph{contact} is an unordered pair of neighboring tails, regardless of head directions. Write $e(A)$ for the number of contacts.

A \emph{bilayer} has all tails in two consecutive coordinate planes. Such a tail set always admits a packing. Point the heads away from the other layer.

\sidefig[.28]{five}{Five bipoles. The three lower tails make two contacts, the upper pair makes one and the layers share two more. Gold segments join tails in contact. Gray segments lead to the five distinct heads.}

\begin{mainthm}
For every integer $N\ge0$, the maximum of $e(A)$ over packings of $N$ bipoles is
\[
 \boxed{B(N)=2N+\floor{N/2}-c(\floor{N/2})-c(\ceil{N/2})},
 \qquad c(k)=\ceil{2\sqrt k}.
\]
A bilayer with layer sizes differing by at most one attains this maximum.
\end{mainthm}

Equivalently, after separating even and odd populations,
\[
 B(2n)=5n-2c(n),\qquad B(2n+1)=5n+2-c(n)-c(n+1).
\]
For example, two $3\times3$ squares have $12$ contacts apiece and nine between them, giving $B(18)=33$. We prove that some maximizer is a bilayer. Whether every maximizer is a bilayer is a separate question.

\newpage
\subsection*{The biplane question}
The model comes from a question about self-assembly. If each molecule has a head and a tail, and only contacts between tails are rewarded, can the geometry of the lattice alone explain why two layers suffice? Istrail and Lam~\cite[\S6, p.~333]{il} state this question for the simple cubic lattice as the biplane packing conjecture.

An early bound by Istrail et al.~\cite{sandia} counts exposed edges in successive slices. Lauria and Istrail~\cite[\S\S6--8]{li} describe that argument, report computations and distinguish two assertions. Their Conjecture~6.2 asks for the contact bound at even populations. Their Conjecture~6.1 asks whether \emph{every} optimal packing has its tails in two adjacent planes. We prove the contact bound and its odd counterpart for distinct heads. We leave the classification of optimizers and the shared-heads problem aside.

\step{What is lost by looking at one layer at a time}
Write $F_z$ for the set of horizontal addresses of tails at height $z$, and let $p(F_z)$ count the planar edges with just one end in $F_z$. Counting planar and vertical contacts separately gives the identity
\[
 e(A)=2N-\tfrac12\sum_z p(F_z)+\sum_z |F_z\cap F_{z+1}|.
\]
For each layer the least perimeter at fixed area is classical~\cite{hh}. The next subsection gives the short proof we need, including a nested construction. For more general edge-isoperimetric problems on grids see Bollob\'as and Leader~\cite{bl}.

The last sum is the difficulty. Two layers contribute at most $\floor{N/2}$ vertical contacts. Already three consecutive tails on a vertical line give two such contacts, and all three can have their heads one step east. Increasing the last sum can therefore pay for part of the increased perimeter. Nadimpalli~\cite[Theorem~4.9 and \S5.1]{nad} proposes a layer argument and notes that it omits contacts between layers. For example, at $N=18$ the displayed bound $(5N-2c(N))/2$ in that argument gives $36$, whereas the value to be proved is $33$.

\step{Methodology}
Batzoglou directed the investigation. Codex developed the arguments, wrote and ran the searches, formalized the theorem in Lean, reviewed the literature and prepared the text and diagrams. This paper reorganizes the 43-page proof in the project archive~\cite{project}. Appendix~\ref{verify} explains how to repeat its finite comparisons. Appendix~\ref{cert} identifies the result checked in Lean and explains where the two proofs differ. The final section describes contributions, review status and computational effort.

\step{Terminology}
Throughout, \emph{occupied} means occupied by a tail. A \emph{vacancy} is a site outside $A$ and may be a head. If $w=h(p)$, we call $p$ the \emph{owner} of $w$. The difficulty with a third layer is already visible at a single tail. Neighbors on both sides of its plane would make two contacts, but they would also occupy both sites that could serve as an out-of-plane head. We must account for the resulting competition for space across the entire packing.

\newpage

\subsection{Why the formula is attainable}
\enlargethispage{.75\baselineskip}
For a finite planar set $X$ let $p(X)$ be its edge perimeter, counting lattice edges with exactly one endpoint in $X$. If $k=|X|$ and $r,s$ count its occupied rows and columns, then
\begin{equation}\label{planar}
 p(X)=4k-2e(X)\ge 2(r+s)\ge 2c(k).
\end{equation}
Indeed each nonempty line has two ends, and $k\le rs$. Throughout, a \emph{run} on a line means a maximal nonempty interval of consecutive occupied sites. Equality in the first inequality requires just one run on each occupied line.

Starting from the empty set, grow a square of side one. From any square of side $l$, add the next column from bottom to top and then the next row from left to right. Each footprint $P_k$ has one run per occupied line. Since
$4l(l+1)<(2l+1)^2<4(l(l+1)+1)$, the occupied line count $r+s$ equals $c(k)$ throughout the construction. Thus $P_k$ has $2k-c(k)$ contacts and $P_k\subset P_{k+1}$.

\widefig{grow}{Growing nested minimizers of perimeter. The sum of the two side lengths increases at $k=10$ and $k=13$ in this example.}

For layer sizes $a\le b$ with sum $N$, at most $a$ contacts join the layers. Superposing $P_a$ on $P_b$ attains the bound
\begin{equation}\label{split}
                       2N+a-c(a)-c(b).
\end{equation}
If $1\le a\le b-2$, shifting one unit of population from $b$ to $a$ changes this optimum by
$1-[c(a+1)-c(a)]+[c(b)-c(b-1)]\ge0$, since $2\sqrt{a+1}-2\sqrt a<1$.
If $a=0$ and $N\ge2$, orient the plane so there are at least two occupied columns. Lift the rightmost occupied column one level and shift it one step left. Contacts to its left become vertical contacts, all other contacts persist, and one can assign fresh outward heads. This reduces to two nonempty layers. Sizes zero and one are immediate. Hence $B(N)$ is the exact bilayer optimum.

\subsection{How the upper bound works}
A tail can have at most five neighbors in $A$. Of the directions from $p\in A$, call one \emph{unused} if it leads neither to a tail nor to $h(p)$. Its destination may be someone else's head. We count directed edges, so two unused directions arriving at the same vacancy are separate. With $\deg(p)$ the number of tail neighbors, set
\begin{equation}\label{def}
 D=\sum_{p\in A}(5-\deg(p))=5N-2e(A),\qquad \psi(N)=5N-2B(N).
\end{equation}
A counterexample would have $D\le\psi(N)-2$. In particular $D$ would be small compared with $N$, since
\begin{align}
 \psi(2n)&=4c(n),& \psi(2n+1)&=1+2c(n)+2c(n+1),\label{psi}\\
 \sqrt{32(N-1)}&\le\psi(N)<\sqrt{32N}+5 &&(N\ge1).\label{round}
\end{align}
For the lower bound drop the ceilings. For the upper bound use concavity and $c(k)<2\sqrt k+1$.

\newpage
\subsection{Guide to the proof}
Assume a counterexample of least population. The deficit is of order at most $\sqrt N$, so all but $O(\sqrt N)$ tails have five contacts. The head of such a tail is forced. Look behind it, at the neighbor directly opposite its head. If that neighbor also has degree five and its head points straight away, the two tails form a \emph{tight rod}. If the heads turn a corner instead, a small square reveals an unused edge. Counting the exceptions shows that almost every tail must lie in a tight rod.

For example, suppose a first failure had $367$ tails. Its score would have to be $862$, since $B(367)=861$ and $B(366)=859$, and a tail of maximum coordinate sum has at most three neighbors. Thus $D=111$. Its longest side would have at least eight levels. The rod bound \eqref{t} forces at least $184+16+9-111=98$ disjoint rods, accounting for at least $196$ of the tails.

Why should many rods be impossible? Each requires eight transverse neighbors. Removing both ends of each column gives a collection of planar sheets and a common bound on their exposed edges. Whenever a row has many rods, we can follow their head assignments across the sheet until they fail. The exposed edges at these failures limit the number of rods on the row. The key is to let perpendicular rows make these demands at the same time. Sections \ref{rays} and \ref{depth} prove and combine the resulting inequalities.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Population & Argument & Location\\\midrule
$1$--$24$ & Planar partitions & \sect{failure}\\
All larger sizes & Common necessary bounds & Sections \ref{failure}--\ref{rods}\\
$25$--$200$ & Shared footprints and local choices & \sect{small}\\
$201$--$39\,999$ & Rod counts, crossings and local choices & Sections \ref{rays}--\ref{middle}\\
$40\,000$ and up & Projection and quadratic estimates & \sect{asym}\\\bottomrule
\end{tabular}
\end{center}
The two finite searches discard information about the packing at each stage. We spell out the retained inequalities so the searches can be repeated without reconstructing any candidate packing. Appendix~\ref{verify} gives reproduction instructions.

\step{Notation used across sections}
Here $i,j,k$ denote distinct coordinate axes from $\{0,1,2\}$. Quantities within one view are always computed anew when the axis changes.
\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule
Symbols & Meaning & Page\\\midrule
$N,e,D,\psi$ & Population, score, deficit and optimal bilayer deficit & \pageref{def}\\
$H_i,h_i$ & Box length and number of internal levels $H_i-2$ & \pageref{dF}\\
$d,F$ & Degree and face population lower bounds & \pageref{dF}\\
$U,V,X_z$ & Two footprints and the sheet after trimming & \pageref{population}\\
$J,J_i$ & Actual remaining deficit and its bound from the box & \pageref{budget}\\
$T,t$ & Number of tight rods and its required minimum & \pageref{t}\\
$R_i$ & Number of runs of tails parallel to axis $i$ & \pageref{runs}\\
$X_{ij},a_{ij}$ & Depth sum and width on normal $i$ for rods along $j$ & \pageref{cost}\\
$T_i,m_i$ & Number of rods along $i$ and its matrix upper bound & \pageref{capacity}\\
\bottomrule
\end{tabular}
\end{center}
\clearpage

\section{A least failure}\label{failure}
Suppose the theorem is false. Fix the least failing population $N$ and a packing of that size with score $e>B(N)$. Every proper subset of tails inherits a legal assignment, so its score is bounded by the bilayer formula.

\step{Small populations}
Slice perpendicular to any axis and sort the nonzero layer sizes as $k_1\ge k_2\ge\cdots$. The axial contacts number at most $N-k_1$ since at least $k_1$ axial lines are occupied. By \eqref{planar},
$e\le3N-k_1-\sum_i c(k_i)$.
To minimize the subtracted quantity let $A(0,b)=0$ and for positive $n,b$ set
\[
 A(n,b)=\min_{1\le k\le\min(n,b)}\{c(k)+A(n-k,k)\}.
\]
This chooses the largest remaining part first. The minima of $k+c(k)+A(N-k,k)$ over $1\le k\le N$ are as follows.
\begin{center}\small
\begin{tabular}{@{}l*{12}{r}@{}}\toprule
$N$ &1&2&3&4&5&6&7&8&9&10&11&12\\
Minimum &3&5&7&8&10&11&12&12&14&15&16&16\\
\midrule
$N$ &13&14&15&16&17&18&19&20&21&22&23&24\\
Minimum &18&19&20&20&21&21&23&24&25&25&26&26\\\bottomrule
\end{tabular}
\end{center}
These are $3N-B(N)$, so $N\ge25$.

\step{Connectivity and the box}
Place two optimal nested bilayers of positive sizes $a,b$ side by side, larger layers below. Translate along the join so that extreme lower tails touch. The two footprints on top remain over their respective lower footprints, so there is no overlap. Assign outward heads. Bilayer optimality gives $B(a+b)\ge B(a)+B(b)+1$. Applying minimality to a component and its complement shows that $A$ must be connected.

Write $H_0\le H_1\le H_2$ for the numbers of lattice levels in the three directions of its smallest coordinate box. All levels occur. In fact $H_i\ge3$ by bilayer optimality. Put $h_i=H_i-2$. A face is the set of tails on an extreme level. For later use put
\begin{equation}\label{dF}
 d=e-B(N-1),\qquad
 F=\min\{1\le k\le N:B(N-k)+3k-c(k)\ge e\}.
\end{equation}
The set in the minimum is nonempty by the layer bound applied to any face. Deleting $k$ tails comprising a face removes at most $2k-c(k)$ planar contacts and at most $k$ others. Thus every face has at least $F$ tails.

\begin{lemma}\label{deletion}
One has $F\ge7$ and $2\le d\le3$. Each tail has degree at least $d$. If $d=2$, then $e-B(N-2)=5$, so there is at most one degree-two tail and each of its neighbors has degree at least four. Every coordinate plane in the box has at least four tails.
\end{lemma}
\begin{proof}
Deleting a tail proves the degree bound, and a tail of maximum coordinate sum has degree at most three. The successive increments of $B$ at $2k$ and $2k+1$ are
$3-c(k)+c(k-1)$ and $2-c(k+1)+c(k)$.
In the range of half-sizes needed below, $c$ increases by at most one in three steps, since $2\sqrt{k+3}-2\sqrt k<1$ for $k\ge9$. Thus $d\ge2$. Equality requires $N=2k+1$, $e=B(N)+1$ and $c(k+1)>c(k)=c(k-1)$. Thus $e-B(N-2)=2+3=5$. Deleting any two tails must lose at least five contacts. Two degree-two tails would lose at most four. A degree-two tail and a neighbor of degree $j$ lose $2+j-1$, so $j\ge4$.

For $2\le j\le6$ the same estimate gives
\[
 B(N)-B(N-j)\ge 2j+\floor{j/2}-2\ge3j-c(j).
\]
For $j=1$ the increment is at least one. This proves $F\ge7$.
Suppose an interior plane has $1\le j\le3$ tails. It has at most $j-1$ contacts within it, since there is no triangle. Deletion loses at most $3j-1$ contacts and separates populations $w,N-j-w$ each at least seven. By \eqref{round} and concavity,
\[
 \psi(w)+\psi(N-j-w)-\psi(N)>
 \sqrt{32}\,(\sqrt6+\sqrt{N-11}-\sqrt N)-5>1,
\]
where the last expression increases from its value at $25$. Thus
$B(w)+B(N-j-w)+3j-1<B(N)$, using $j\le3$. This contradicts minimality.
\end{proof}
\section{Trimming columns}\label{columns}
Choose any axis $i$ as vertical. Call its length $H=H_i$ and the other two lengths $x,y$. A column at planar address $a$ has height set $H_a$ (a set, in contrast with the box lengths $H_i$). Delete its bottom and top tails, counting a singleton only once, and denote the remaining heights by $I_a$. Keep the original heights, including all gaps. Define
\[
 U=\{a:|H_a|\ge1\},\qquad V=\{a:|H_a|\ge2\},\qquad X_z=\{a:z\in I_a\}.
\]
We call $U,V$ the footprints and $X_z$ the trimmed sheet at height $z$. Put $u=|U|$, $v=|V|$, $\delta=u-v$. Thus
\begin{equation}\label{population}
               N=u+v+\sum_z|X_z|.
\end{equation}

\subsection{The exact count}
Write $\beta(L)=\min(2,|L|)$ for a height set. On an unordered bond of adjacent addresses $a,b$, define the remainder $\rho_{ab}$ by
\begin{equation}\label{trim}
 |H_a\triangle H_b|=
 |\beta(H_a)-\beta(H_b)|+|I_a\triangle I_b|+\rho_{ab}.
\end{equation}
It is nonnegative. In fact $\rho_{ab}/2$ is
\[
 \min(\beta(H_a),\beta(H_b))-|H_a\cap H_b|+|I_a\cap I_b|.
\]
Of the common heights, only the first and last can be lost in trimming, with at most one lost if either column is a singleton. This proves the assertion even along the outer boundary.

\sidefig[.31]{trim}{Height increases to the right. The columns share heights $2,4$, yet the trimmed tails (red) lie at different heights. Both sides of \eqref{trim} equal two with $\rho_{ab}=0$.}

An exposed sheet edge goes from a point of $X_z$ to a planar neighbor outside $X_z$. Let $q_z$ count these edges except for assignments from their sources to their own heads. In particular, an edge to a tail removed by trimming \emph{is counted}. Write $q_*=\sum_z q_z$. Let $L$ be the number of unused axial directions at trimmed tails. At column extremes count all axial directions to vacancies, including assigned heads, except for the outward direction at each end. Call this last count $Z$, and put $\rho=\sum_{\{a,b\}}\rho_{ab}$.

\begin{lemma}[Column identity]\label{ledger}
Writing $p=p(U)$ and $q=p(V)$, the amount remaining after paying for the footprints is
\begin{equation}\label{budget}
 J:=D-p-q-\delta=\rho+Z+q_*+L .
\end{equation}
\end{lemma}
\begin{proof}
Summing \eqref{trim} counts all planar edges from tails to vacancies. The first term gives $p+q$ by nesting. The others give $\sum_z p(X_z)+\rho$. Axially the extremes contribute $2u+Z$, with two directions even at a singleton. Subtract one assigned edge per tail. The extremes account for $u+v$ such subtractions, leaving $2u-(u+v)=\delta$. For a trimmed tail its own assignment removes one planar sheet edge or one axial vacancy, leaving precisely its contributions to $q_*$ and $L$.
\end{proof}

For planar $X$, let $\partial_X(a)$ count exposed directions at $a\in X$. Put $r_+=\max(r,0)$ and
\[
 Q(X)=\sum_{a\in X}(\partial_X(a)-1)_+,\qquad
 \gamma(k)=
 \begin{cases}0&k=0,\\3&k=1,\\4&k\ge2.\end{cases}
\]
Then
\begin{equation}\label{corners}
 q_z\ge Q(X_z)\ge\gamma(|X_z|).
\end{equation}
The first bound removes at most one edge per site. For the second, when $|X|\ge2$, maximize each of the four signed sums of the two coordinates and choose a maximizing site for each sum. It has two specified perpendicular exposures. A site with two or three exposures can serve at most one or two signs, respectively. Even an isolated site cannot serve all four, since another point beats it for some choice of signs. Thus the four choices are covered by $Q(X)$. The smaller sets give the stated values directly.

\begin{corollary}\label{view}
In every view some trimmed sheet has at least three tails, and
\begin{align}
 u&\ge x+y-1,\quad p\ge2(x+y),\quad
 q\ge2\max\{c(v),x+y-2\floor{\delta/4}\},\label{foot}\\
 4&\le J\le J_i:=D-4(x+y)=D-16-4(h_j+h_k),\label{Ji}
\end{align}
where $j,k$ are the other axes.
\end{corollary}
\begin{proof}
Stack $V$ on $U$. Its deficit is $p+q+\delta\ge\psi(u+v)$ by bilayer optimality. If all sheets have at most two tails, the total of \eqref{corners} is at least $2k+(k\bmod 2)$ for $k=N-u-v$. Adding two tails raises $\psi$ by at most four and adding one raises it by at most three from sizes at least two, by \eqref{psi}. When $k>0$ a column has at least three tails, so $u+v\ge2$. Thus \eqref{budget} gives $D\ge\psi(N)$ also in this case, impossible.

The projection $U$ is connected and spans the board. A spanning tree needs at least $x-1$ steps in one direction and $y-1$ in the other. Each line missing from $V$ corresponds to a whole coordinate plane consisting of singletons in this view. By Lemma~\ref{deletion} it uses at least four of the $\delta$ singletons. Apply this separately to rows and columns and use \eqref{planar}. The bounds give $p+q+\delta\ge4(x+y)$. Now use the large sheet and \eqref{corners}.
\end{proof}

\subsection{A bound on changes of height set}\label{interfaces}
A column is \emph{flanked} if it contains three consecutive tails. Write $f$ for the number of such columns. The next estimate will be used for both very short and very populous boxes.

\begin{lemma}\label{unequal}
At most $J$ neighboring pairs of columns in $V$ have different height sets. Consequently
\begin{equation}\label{flank}
                  f+\gamma(f)+2c(v-f)\le q+2J .
\end{equation}
\end{lemma}
\begin{proof}
On a bond in $V$ the contributions to $\rho+q_*$ sum to $|H_a\triangle H_b|$ less the number of planar assignments across that bond from trimmed tails. Each such assignment uses a different height of the symmetric difference. If the sum is positive, count one unit on that bond.

Otherwise every difference is an assignment from a trimmed tail, so the extremes of the union are shared. Take the lowest difference $z$, say $(a,z)$ owns $(b,z)$. At $z-1$ the two columns agree. If both sites are vacant, take the unused downward direction at $(a,z)$ in $L$. Its tail's assignment recovers the bond. If both are occupied, take the direction from $(b,z-1)$ to $(b,z)$, already owned by $(a,z)$. This counts in $L$ or in $Z$ at the minimum, since the common maximum is higher. Its destination's owner recovers the bond. The two cases have opposite signs, proving disjointness.

Partition the flanked columns by exact height set and put the remaining columns of $V$ in one further class. Every member of a flanked class is on its boundary. A middle tail of a consecutive triple must use a planar head, at a height missing in the neighboring column. The class perimeters therefore sum to at least $f+\gamma(f)$ on the flanked part by \eqref{corners} (the function $\gamma$ is subadditive). The remaining part costs at least $2c(v-f)$. Every internal boundary joins unequal columns and is counted twice, proving \eqref{flank}.
\end{proof}
\section{Forcing many tight rods}\label{rods}
Two neighboring tails are an \emph{outward pair} if their heads point directly apart along their common line. Their four sites, in order, are head, tail, tail, head. A pair is a \emph{tight rod} if both degrees are five. Its tail sites then have all eight transverse neighbors. The only possible partner of $p$ is $2p-h(p)$, so distinct outward pairs have disjoint four-site intervals. Write $T$ for the number of tight rods. It does not depend on our choice of heads, since all degree-five heads are forced.

\sidefig[.29]{cross}{A vertical tight rod. The two central tails have five neighbors each. Every transverse neighbor shown is compulsory, even at the edge of a larger packing.}

We want to bound $N-2T$, the number of tails outside tight rods. First we give each such tail one of $2D$ distinct places. We will then count places necessarily left over near supporting planes of the packing.

\subsection{An allocation on directed edges}
Give each unused edge a source slot and a target slot. Even when edges meet at a site, their slots are distinct. An \emph{exit} of an outward pair is an unused edge from either member.

\begin{lemma}\label{allocation}
One can assign distinct slots to all $N-2T$ tails outside tight rods. The following slots remain free simultaneously.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At a tail with $b$ unused edges there are at least $(b-1)_+$ free source slots, except that the bound is $(b-2)_+$ if it has a degree-five outward partner.
\item On an unused edge $p\to w$ that is not a pair's sole exit, the target is free if $w$ has no owner. It is also free if $w=h(o)$ and $o+p-w$ is a tail whose head axis agrees with that of $o$, perpendicular to $p-w$.
\end{enumerate}
\end{lemma}
\begin{proof}
A nontight pair with two or more exits takes two source slots, one at each tail when possible. A pair with just one exit takes both slots of that edge. An unpaired tail of degree below five takes one of its own source slots. This proves (i).

For a remaining tail $t$ of degree five let $i=h(t)-t$. The tail $x=t-i$ has head $v=x+k$ with $k\perp i$, since $t$ is unpaired. Thus $y=t+k$ is a tail and $y\to v$ unused. Request its target. Given any requested edge $p\to w$ with owner $o$ of $w$, one can recover the requester and its head direction as
\begin{equation}\label{recover}
                    z=o+p-w,\qquad h(z)-z=p-w .
\end{equation}
Different requests therefore do not conflict with each other.

\sidefig[.32]{square}{The request of $t$ uses the dashed edge to the head of $x$. Translating $x$ by $y-v$ recovers $t$. The only obstruction is a pair at $y$ with no other exit.}

Suppose $y\to v$ is a pair's sole exit. Translate $y$ to zero. Write $J$ for its partner, $-J$ for its head, $-I=v$ and $K=t$. Then $x=K-I$ and $h(t)=K+I$. The three signed units use different axes. The exit is transverse to the pair, $I\perp K$ by the square, and $K$ is neither the partner nor the head of $y$. In this local argument $J$ denotes a vector.

The sites $a=I$ and $b=K-J$ are tails, the first because there is no second exit and the second by the degree of $t$. In the following list take the first unused edge that is not a sole exit.
\[
                      a\to h(t),\qquad b\to h(y).
\]
Both edges are unused since their targets are owned by other tails. For the first, \eqref{recover} gives $z=y$, paired. For the second, $z=t$ but its head direction is $I$ instead of $K$. Neither target has an original request.

\widefig{reroute}{Two parallel slices, separated by $K$. The positive $I$ direction is right and $J$ is up. The first replacement edge goes from $a$ into the second slice, the second from $b$ back into the first. The open circle is needed if both are sole exits.}

If both are sole exits, the pair at $a$ runs along $J$. Its exit is along $K$ and its neighbor $y$ on the $I$ axis belongs to a different pair. Likewise the pair at $b$ runs along $I$, since $t$ is unpaired. We must have $h(a)=a-J$, for a head at $a+J$ would give the pair at $y$ another exit from $J$. If $b$ pointed along $-I$, its mate $b+I$ would have a second exit along $-K$ to $a-J$. Thus its mate is $b-I$. One step from there along $-K$ is $c=-I-J$, necessarily occupied for the same reason. Both $-I$ and $-J$ are owned by others, so $c\to -J$ is unused and cannot be a sole exit. Take its target. Here $z=-I$ is vacant.

For completeness, the destination edge recovers the original conflict in all cases. Compute $z$ by \eqref{recover} using the destination's owner $o$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Destination & Status of $z$ & Original edge\\\midrule
$a\to h(t)$ & paired tail & sole exit of the pair at $z$\\
$b\to h(y)$ & unpaired tail & sole exit of the pair at $o$\\
$c\to h(y)$ & vacancy & sole exit of the pair at $o$\\\bottomrule
\end{tabular}
\end{center}
Thus all replacements are distinct. Each ends at an owned head. In the first two rows the head axes of $z$ and $o$ are perpendicular. In the last there is no tail at $z$. An original request needs $z$ to point along $p-w$. This proves (ii).
\end{proof}

One useful consequence is that an unowned vacancy $w$ with just one or two tail neighbors provides a free target. Indeed, if $p\to w$ is a sole exit with partner $p+j$, then $w+j$ must also be a tail to avoid a second exit. If these are the only neighbors, a sole exit from $w+j$ would require the very same partner $p+j$, impossible.

\subsection{Free slots on the four planar diagonals}
For now assume minimum degree three. Fix a vertical axis $z$ with $H$ occupied levels. We claim at least $4H+8$ slots are free, using only planar edges for the \emph{targets}. This holds for any matching.

At each occupied height maximize $x+y$, giving an empty height value $-\infty$. Split the maximizing sites into runs in direction $e_x-e_y$. Write $l$ and $u$ for the numbers of strictly lower and strictly higher maxima in the two adjacent planes. We count
\begin{equation}\label{runpay}
                            (1+l-u)_+
\end{equation}
free slots per run, doing the same for each of the four signed sums. Two lower neighbors would give four vacancies at a tail, impossible. Two cases have positive demand.

\step{One lower and one higher}
Reflect so the lower plane is below. Every tail on the run has vacancies in directions $+x,+y,-z$, hence degree three. A source slot suffices. If none is guaranteed by Lemma~\ref{allocation}, every tail has a degree-five partner. Denote the three possible head directions by $L,R,V$, respectively.

An $L$ at $p$ needs a predecessor $p-e_x+e_y$ because its mate $p-e_x$ needs this neighbor. An $R$ needs a successor. Consecutive $R,L$ would require the same mate. Thus a $V$ must occur and all earlier sites are $R$. Take the first $V$ at $p$ and use the target at $w=p+e_y$ on the edge from $p$. There are two unused edges at $p$. The only other possible planar owner is a predecessor pointing along $+x$, excluded. The lower plane cannot own $w$. If the owner is above $w$, it points down and its translate by $p-w$ is the mate $p+e_z$ pointing up. Either way Lemma~\ref{allocation}(ii) applies. The last $V$ gives the alternative direction $+x$ by symmetry.

\sidefig[.32]{diagonal}{A forbidden $R,L$ on one run. Both red sites with arrows would require the open site as their outward partner. The dashed line orders the sites of the run.}

\step{Neither higher}
Call this a weak maximum. A run of length $r$ has $r+1$ outward planar candidates. They have no axial tail neighbor, since their planar score exceeds both neighboring maxima. Only sites of the run can own them. An unowned candidate has just one or two tail neighbors and supplies a free target. If $l=1$ we also need a source. Without a guaranteed source the preceding argument forces a $V$, whose degree-five mate would need a planar neighbor of higher score in the adjacent plane. That is impossible.

\step{Simultaneous use of the four signs}
A source used above has exactly two planar vacancies and one axial vacancy. These determine the sign uniquely. For the first case, order the signs as $x+y,-x+y,-x-y,x-y$ and choose target directions $+x,+y,-x,-y$, respectively. Both outward choices were available. A $V$ supplying such an edge cannot supply an edge at a weak maximum, since its mate has all four planar neighbors.

Pool all weak runs at one height. For a single sign different runs have disjoint candidates. Opposite signs cannot share a candidate, and a tail common to opposite extremes would have no planar neighbor. Adjacent signs, say $x+y,x-y$, can share a candidate only with a common possible owner one step to its left. Indeed any other planar neighbor would exceed at least one of the two maxima. The common neighbor belongs to both runs and determines the shared site. There are no triple intersections. Thus each duplication of a candidate is offset by a distinct duplication of a possible owner. The number of distinct candidates less the number of possible owners is at least the number of runs, as required.

For each sign and height there is at least one run. Summing $1+l-u$ over occupied heights cancels comparisons between occupied neighbors and adds two per interval of occupied heights. This proves the claimed $4H+8$.
\subsection{Ten axial targets}
\begin{proposition}\label{axis}
Suppose the minimum degree is at least three and every outer coordinate face has at least five tails. On any axis with $H$ occupied levels,
\begin{equation}\label{axisbound}
                         2D-N+2T\ge4H+18.
\end{equation}
\end{proposition}
\begin{proof}
Choose the matching before making the allocation. We will arrange ten free axial targets in addition to the preceding planar targets and source slots. The value of $T$ is unchanged.

For each of the eight signed coordinate sums take its set of maximizers, called a top set. Reflect axes locally so that the sum is $x+y+z$. Each top tail has exactly the three inward neighbors, so determines its sign uniquely. Any possible owner of one of its outward candidates must be on that same top set. We can therefore rematch the eight sets independently.

Give an entire set heads in direction $+x$. A top tail $p$ has $p+e_z$ unowned precisely when $p+e_z-e_x$ is absent. This gives one free axial target per run in direction $e_z-e_x$, as $p$ has two unused edges. We can use $+y$ instead. A nonsingleton cannot be a single run in both directions and thus gives at least two targets. With two or more nonsingletons we are done.

If all sets are singletons, choose two opposite signs. If exactly one is larger, choose the sign opposite that set. Each chosen singleton will give a further target, by a second rematching. In its reflected coordinates let $p$ be the unique maximum, of sum $M$, and let $E$ consist of tails of sum $M-1$. Match all of $E$ in directions $+x,+y$. At a fixed height each consecutive diagonal run of length $r$ has $r+1$ ordered candidates, disjoint from those of other runs. Omit $p$ if present, otherwise any one, and match the remaining candidates in order. Among sites of sum $M$ only $p$ is occupied and only $E$ can own a vacancy there. In the case of two opposite choices the two source layers are disjoint. Indeed $p-e_x$ has at least two neighbors of sum $M-2$. If the minimum were $M-2$ its top set would not be a singleton.

A tail in $E$ that is top for another sign must be a neighbor $p-e_j$ with just sign $j$ flipped. Otherwise its three neighbors would all decrease the original sum, forcing the original sign, or two of them would have to equal $p$. The other top set is thus a singleton by our choice. Its axial candidate stays unowned since its head stays planar. All the targets obtained so far are preserved.

We claim that $p-e_x$ and $p-e_y$ cannot both be top tails. Translate $p$ to zero. The two supporting inequalities would give
\[
                             z+|x-y|\le1 .
\]
At height one there could be no planar neighbors and no higher tail, contrary to minimum degree three. Thus zero is the highest level. On it each of the two outer diagonals $x-y=\pm1$ has just its designated singleton. Each site on the middle diagonal needs two planar neighbors, hence must be one of the at most two common neighbors of those singletons. This gives at most four tails on the highest face.

Consequently at greatest height in $E$ we can choose a tail $q$ on no top set. At the height of $p$ use the preceding claim, and higher up no member of $E$ can be a top tail. The site $q+e_z$ has sum $M$ and lies above $p$, hence is vacant. Only $E$ can own it. A planar owner would be higher in $E$ and $q$ points sideways. The edge to it cannot be a sole exit either. A degree-five partner opposite the planar head of $q$ would need a neighbor directly above the partner, again higher in $E$. This proves that the target is free. The new sources are distinct and on no top set. Counting the free slots proves \eqref{axisbound}.
\end{proof}

\subsection{Bounds used in the searches}
Return to a least failure. If it has a degree-two tail, delete that tail. By Lemma~\ref{deletion} the resulting minimum degree is at least three, every face retains at least six tails and every coordinate value survives. Restoring the tail preserves all earlier tight rods, since a degree-five tail cannot acquire another neighbor. The quantity $2D-N+2T=9N-4e+2T$ increases by at least one. Thus Proposition~\ref{axis} on the longest axis gives, in either case,
\begin{equation}\label{t}
              T\ge t:=\max\{0,\ceil{N/2}+2H_2+9-D\}.
\end{equation}
We may select exactly $t$ rods whenever convenient.

Put $I=h_0h_1h_2$ and $V_{\rm box}=H_0H_1H_2$. We use
\begin{equation}\label{volume}
            2N+I\le2V_{\rm box},\qquad
            2t\le I\quad\text{if }H_0\ge5.
\end{equation}
At least $N-(V_{\rm box}-I)$ tails are strictly interior, and their distinct heads need vacancies within the box. Each rod has internal transverse coordinates, and its four-site interval uses at least two strictly interior sites under the stated length condition. These intervals are disjoint.

\sidefig[.35]{rods}{Two rods on a line, packed as closely as possible. Even their two intervening heads must be distinct. Thus no line parallel to axis $i$ can contain more than $\floor{(H_i+2)/4}$ rods, allowing one external head at each end of the line.}
\section{The finite reduction through 200}\label{small}
We first give the smaller search. Its final test, a weighted sum of local constraints, will be used a second time in \sect{middle}. In both searches a \emph{record} specifies a shape $(H_0,H_1,H_2)$, a population $N$ and a deficit $D$. Thus the score $e$ and the bounds $d,t$ are determined. It is essential to allow every score
\begin{equation}\label{scores}
                          B(N)<e\le B(N-1)+3.
\end{equation}
We use a separate record for each possibility.

\subsection{The same two footprints at every height}
Let $R_i$ count all runs of tails parallel to axis $i$. Each run of length $r$ has $r-1$ contacts in its direction, so
\begin{equation}\label{runs}
                         \sum_i R_i=3N-e=(N+D)/2.
\end{equation}
Use the notation of \sect{columns} with $x\le y$. Write $R=R_i$ and $g=R-u$ for the number of internal gaps, one between successive runs of a column. In each of the $H-2$ internal planes write $k=|X_z|$ and mark the $m$ tails of $X_z$ using axial heads. A mark uses one end of a gap. A given gap receives at most one mark from this plane. Two marks in total at the gap would require two distinct vacancies, two trimmed tails and a further tail beyond each. Thus
\begin{equation}\label{marks}
 \sum k=N-u-v,\quad 0\le m\le\min(k,g),\quad
 \sum m\le G:=\begin{cases}g&H\le5,\\2g&H\ge6.\end{cases}
\end{equation}
If $K$ is the largest $k$, then
\begin{equation}\label{peak}
             K\ge3,\qquad \max(0,2F-R,K+F-R)\le k\le v .
\end{equation}
Indeed, intersect the two sets of runs meeting the two end faces. At least $2F-R$ runs meet both, giving a tail in every trimmed sheet. Intersect instead the $K$ runs of a largest sheet with those meeting the bottom face. At least $K+F-R$ of them pass through every intermediate height below it. Use the top face above it. At the largest sheet itself $R\ge F$ suffices.

\sidefig[.34]{runs}{A section through six columns. At the indicated height three tails survive trimming. The fifth column contributes two runs, neither passing through that height. Counting only columns would give a false intersection bound.}

Let $P(k,m)$ be a lower bound on the perimeter of a $k$-set on this board admitting distinct adjacent planar heads outside the set for all but at most $m$ members. Allow heads off the board. Every actual sheet is such a set. Moreover, \emph{each} sheet requires
\begin{equation}\label{shared}
              p\ge P(u,m+2(u-k)),\qquad q\ge P(v,m+2(v-k)).
\end{equation}
To see this, enlarge $X_z$ to $U$ or $V$ one site at a time. The new site may itself be unmatched and it can destroy at most one previous assignment by occupying a head. This is why the same two perimeters must satisfy all the estimates.

The axial boundary has $2R$ edges. Summing \eqref{trim} for the planar boundary and subtracting $N$ gives
\begin{equation}\label{sheetcost}
                  p+q+\delta+2g+\sum(P(k,m)-k)\le D.
\end{equation}
In particular, for $H\le5$ we have $g\le J\le J_i$, since $P(k,m)\ge k-m$ for our bounds below.

\subsection{Computing planar perimeters}
For $3\le x\le y$, $x\le8$, $y\le12$, $x+y\le18$ and $0\le m\le14$, use the exact minimum for $P(k,m)$, replacing $m$ by $\min(m,k)$ within this table. Use $1000$ for an impossible entry, larger than any relevant budget. For every other query use
\begin{equation}\label{fallback}
             P(k,m)=2\max\{c(k),\ceil{(k-m+\gamma(k))/2}\}.
\end{equation}
At least $k-m$ sites have an exposed edge. The edges beyond the first at each such boundary site contribute $Q(X)\ge\gamma(k)$ in total. Perimeters are even, so \eqref{fallback} is valid and bounds the exact entries from below.

Here is a recurrence for the exact table. Sweep the cells row by row, with $x$ cells per row. Store the most recently visited cell in each column, initially a spent vacancy. Its four possible states are a free or spent vacancy and a waiting or satisfied tail. At a fixed step, state vector, population and number of marks spent, retain the maximum number of contacts. Start with zero counts.
\begin{enumerate}
\item Introduce a free vacancy or a waiting tail. Satisfy a boundary tail immediately by a private exterior head. The exterior head has just one neighbor on the board, so changing to that head can only release an internal vacancy.
\item Either make no assignment or match the new cell with the preceding cell in the row or the cell above. A match needs one waiting tail and one free vacancy. Make them satisfied and spent. Independently count all new tail adjacencies to the left and above.
\item Replace the cell above in the stored vector, charging one mark if that cell still waits. Once forgotten it has no unvisited neighbors. Discard paths exceeding the mark limit.
\end{enumerate}
No tail waits in the last row. Maximize the contact count over the final vectors and at most $m$ marks. Return $4k$ minus twice that maximum. Every internal assignment is decided at its later endpoint, and a forgotten cell has no further effect. This proves exactness by induction on the sweep.

\subsection{Enumeration of runs}
For each score in \eqref{scores} with $25\le N\le200$, try all ordered lengths $3\le H_0\le H_1\le H_2$ satisfying \eqref{Ji} ($J_i\ge4$) and \eqref{volume}. For each axis find the least passing $R$, starting at $\max(F,\ceil{N/H})$. This is a lower bound from the face size and the maximum length of a run. Stop when even lower bounds on the other axes would exceed \eqref{runs}. For fixed $R$ enumerate
\[
 \max(F,x+y-1,\ceil{N/H})\le u\le\min(R,xy),\qquad
 3\le v\le\min(u,N-u-3).
\]
Use even $p,q$ satisfying \eqref{foot} and $p+q+\delta+2g-G+4\le D$. The latter follows from \eqref{sheetcost}, \eqref{marks} and the compulsory large sheet. Try lists of $H-2$ pairs $(k,m)$ satisfying \eqref{marks}, \eqref{peak}, \eqref{shared} and \eqref{sheetcost}. After \eqref{peak} all conditions are invariant under permuting the sheets, so take $k$ nonincreasing.

Equivalently start with budget $D-p-q-\delta-2g+G$. Subtract $P(k,m)-k+m\ge\gamma(k)$ per sheet and require at least $G-\sum m$ at termination. This last step prevents an unused mark from becoming free budget. With remaining budget $b$ and maximum size $z\ge2$, at most $z\floor{b/4}+\one_{b\bmod4=3}$ tails fit. A nonsingleton costs at least four and a singleton three. For the upper estimate one may replace four singletons by three groups of size $z$, and two or three singletons by one or two such groups, respectively.

Reject a record if the three minima sum to more than \eqref{runs}, or if some axis has no passing value. Over 114 scores, the initial 2,582 records leave 38 records of 20 shapes.

\subsection{A local test in a box}\label{local}
We finish with a relaxation in which sites describe their neighbors, edges can carry rods and squares check consistency. This step needs only a finite list of records. Use a nonnegative variable per option below. The variables at each one location form a block with sum at most one. The remaining mass represents the empty option.

\begin{enumerate}
\item \textbf{Sites.} Choose a subset of $j$ occupied neighbors in the box, $2\le j\le5$, and a head in any remaining direction. At boundary sites fix one exterior head as in the planar sweep. This preserves every degree-five assignment. At each site require its tail mass plus all incoming head mass to be at most one.
\item \textbf{Edges.} A unit edge inside the box has one nonempty option, selection as a rod. At each endpoint bound its mass above by the mass of degree-five choices with head pointing directly away from the other endpoint.
\item \textbf{Squares.} On each unit coordinate square choose a nonempty subset of corners. For each corner and each of the four occupancy patterns on its two square neighbors, equate two sums. On the site side sum the tail choices at the corner declaring that pattern. On the square side sum the options containing the corner and realizing that pattern. The opposite corner is unrestricted.
\end{enumerate}

Require total tail mass $N$, total $5-j$ over tails at most $D$, degree-two mass at most $3-d$, and selected rod mass at least $t$. These constraints hold for the indicator variables of an actual packing by Lemma~\ref{deletion} and \eqref{t}. When all records tested together have $d=3$, degree-two options may be omitted.

Write the rows as $Mx\le b$, with some rows designated as equalities. Block caps may also be included as rows. Let $y$ be any integer multipliers, nonnegative except on equalities. The test for impossibility is
\begin{equation}\label{dual}
              \sum_{\text{blocks }G}\min\{0,\min_{j\in G}(y^TM)_j\}> y^Tb .
\end{equation}
An empty block contributes zero. Indeed, the left side bounds $y^TMx$ from below by minimizing separately over each block with its empty option. The rows bound it from above by $y^Tb$. For instance, one corner multiplier adds a charge on the site side and subtracts it on the square side. An actual packing incurs net zero for that row.

\step{Finding the integers}
For each shape mix the right sides of its records by nonnegative weights of sum one. Introduce $s\ge0$, add $s$ to actual tail mass in the population equation, and relax each of the other three global bounds by $s$. Minimize $s$ by linear programming (we use HiGHS via SciPy~\cite{highs}). For efficiency add rows related by coordinate reflections and use one price per orbit. Multiply row marginals by $-10^8$, round to integers and clamp negative inequality multipliers to zero. Discard the mixing equation and the auxiliary variables. This procedure merely proposes $y$. Check \eqref{dual} for every original record using integer arithmetic, once with grouped variables and once directly at all locations in the physical box.

All 38 records give strict inequalities, including five with $t=0$. This proves that a least failure has $N\ge201$. The next reduction leads back to precisely the same test.
\section{Two rays from the same rod}\label{rays}
We now need an upper bound on how many rods a packing can contain. In a plane normal to the viewing axis, a rod parallel to the plane is called \emph{transverse}. Its two tails survive trimming, since both have two axial neighbors. The planar heads of a transverse rod point in opposite directions. Following parallel copies of these two assignments out to the boundary will give a lower bound for $J$ in \eqref{budget}.

\begin{proposition}[Paired rays]\label{paired}
On each trimmed sheet choose $r$ horizontal rods on one row and $s$ vertical rods on one column. The choices may vary with height and either family may be empty. Put $\mu(k)=\min(k,2)$. Then
\begin{equation}\label{pairedineq}
            2J\ge \sum_{\rm sheets}\bigl(8(r+s)-r\mu(s)-s\mu(r)\bigr).
\end{equation}
\end{proposition}

The factor two permits half units in the underlying count. A sheet with one family contributes $4\max(r,s)$ to the bound for $J$. With both it contributes at least $3(r+s)$. The sum over heights is important. A ray may need a unit on a neighboring sheet.

\subsection{Proof of the paired-ray bound}
\begin{proof}[Proof of Proposition~\ref{paired}]
Give two units to every directed edge in $q_*$, every unused axial direction counted in $L$ and each unit of $\rho$ in \eqref{budget}. On a sheet draw the planar assignments as arrows. Call a tail with an axial assignment marked.

From a horizontal rod translate both arrows up the page, and separately both down the page. From a vertical rod translate them left and right. Each arrow travels on its own, perpendicular to its direction, along a line called its track. Continue while the translated arrow occurs with the same displacement and source in the sheet. Since the sheet is finite there is a first failure. If $v\to b$ is the last copy and $u\to w$ the first failed translate, use the following rule.
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Condition & Stop & Edge hit\\\midrule
$u$ outside the sheet, regardless of $w$ & straight & $v\to u$\\
$u$ inside, $w$ outside & side & $u\to w$\\
$u,w$ both inside & return & $w\to b$\\\bottomrule
\end{tabular}
\end{center}
Each hit counts in $q_*$. In the straight case $v$ already points to $b$. In the side case $u$ did not choose $w$, and in the return case $b$ belongs to $v$. Here and below, outside a sheet includes a tail erased by trimming.

\widefig{stop}{Each ray travels up the page with a rightward arrow. Filled circles are sheet tails. The blue arrow is the last copy and the gold arrow the directed edge charged.}

\step{Which hits can coincide}
Put the intersection of the selected row and column at the origin, choosing a missing line arbitrarily. In each traveling pair call the ray from the tail farther from the origin \emph{outer} and the other \emph{inner}. The tails are consecutive, so this is unambiguous even on an axis. Travel and head direction are different. A ray traveling horizontally carries a vertical arrow.

Consider a downward edge $(x,y)\to(x,y-1)$. A ray traveling horizontally can hit it only by a side stop. This requires $x\ne0$ and fixes the track, direction of travel and arrow. A ray traveling vertically can hit it straight only for $y\le0$, or by return only for $y\ge1$. In the first case the source fixes the track, in the second the unique owner of the target does. There is at most one ray of each family, since the starting intervals on a line are disjoint.

At a double hit reflect to $x>0$. The rightward ray points down at $(x-1,y)$. In the straight case $y=0$ is impossible, since $(x-1,0)$ would be the launch head or the launch mate, neither carrying a downward arrow. Thus $y<0$. The straight ray points right since $(x-1,y)$ is occupied. Both rays are outer. In the return case the owner of $(x,y-1)$ must be at $(x+1,y-1)$, since $(x-1,y-1)$ is already a head. Both rays are inner. Rotations and reflections exhaust all directed edges.

\step{Units at the stops}
Give each ray one unit at its hit. If an outer straight ray has a single hit and a perpendicular straight ray ends at the same site, reserve the spare unit of the outer edge for a possible request from another sheet. Each traveling pair should obtain at least three units. Take the third at the inner edge if single, otherwise at the outer edge if single and unreserved.

If no perpendicular track lies strictly ahead of the launch line, take all four units. Indeed, the classification shows that any double needs a perpendicular track strictly ahead. For a reservation the other straight ray must reach the failure site, again strictly ahead. A vertical rod has consecutive tails, so its two tracks meet at most one of the two open half-planes above and below the selected row. Thus the $s$ such rods meet at most $\mu(s)$ of them. Once every shortage of a third unit is covered, each horizontal rod earns at least $8-\mu(s)$ and each vertical one at least $8-\mu(r)$, proving \eqref{pairedineq}.

\step{When the inner hit is double}
The only possible shortage involves an inner double. Rotate and reflect it to a downward hit with
\[
       p=(a,b),\qquad z=(a+1,b),\qquad g=(a,b-1),\qquad a,b\ge1.
\]
The rightward ray points down through column $a-1$, and the upward ray points left through row $b-1$. The side and return stops give the same edge $p\to g$. We call the two sites $p,z$ its corner. Both belong to the sheet. Their outer partners travel on row $b+1$ pointing up and on column $a+2$ pointing right.

\sidefig[.45]{inner}{An inner double with $a=b=3$. Both rays stop at the gold edge. The dashed tracks belong to their partners. We have drawn only the launch arrows of the partners.}

For either pair to run short, its outer ray must have a double hit or a reservation. In both cases a perpendicular ray must reach the outer track at the last aligned position or the first failed position. For a double these are the sources of the straight and side stops, respectively. For a reservation the two straight stops have the same failure site. The competing ray must have carried its prescribed arrow at every earlier position.

\step{The pair traveling right}
If short, its outer ray still points up at column $a$. Otherwise the competing vertical ray would have to reach row $b+1$ in a column no farther than $a$, crossing row $b$. Before column $a$ the downward arrows on row $b$ block it. At column $a$ such a ray would have had to carry an arrow at $g$ on row $b-1$, even when that row is its launch row. But $g$ is a head. Thus the north neighbor of $p$ points up. West and east of $p$ are tails, and $g$ is already owned. Hence $p$ is marked. Request one unit there.

\step{The pair traveling up}
If short, its outer ray still points right at row $b$. To interfere earlier, a horizontal ray would have to pass column $a+1$ in a row at most $b$. On rows $1$ through $b-1$ the leftward arrows block its passage. On row $b$ the rightward ray already stops at $p$. Thus the east neighbor of $z$ points right. If $z$ is marked, request a unit there. Otherwise it must point north to $c=(a+1,b+1)$, since its other three neighbors are tails. In this case even row $b+1$ is blocked at $c$, so the outer ray points right also at the east neighbor of $c$.

Use one unit on the edge from this last neighbor into $c$. The edge is unhit. A straight stop would require a vertical arrow at its source, which points right. A side stop would require a left arrow immediately below the source, where the arrow also points right. A return would require the upward arrow at $z$ on a rightward ray, whereas the ray on that row points down. The owner of $c$ recovers $z$.

\step{Separation of requests}
Within one open quadrant distinct inner doubles use distinct inward tracks of each family, since a ray has just one stop. Parallel inward tracks there are at least four apart. Their launch tails have identical offsets in disjoint four-site intervals on the same line. Each corner consists of the intersection of the two tracks and one neighbor toward an axis. Thus distinct corners in that quadrant are separated by at least three lattice steps. The two sites of one corner are adjacent, with no common neighbor. Every corner lies strictly in its quadrant. Consequently a site can neighbor at most one requesting site per open quadrant, and its four neighbors meet at most two open quadrants. No site neighbors more than two requests, and no corner site requests twice.

\step{Paying a request one height away}
At a requesting mark $x$ we have three specified sheet neighbors. Two in perpendicular directions have planar heads, and the third lies opposite one of them. For $p$ they are west, north and east. For $z$ they are south, east and west. Follow the axial head of $x$ from height $h$ to $t=h\pm1$. Inspect those three columns at $t$.

\step{A physical vacancy}
If a neighbor's position there is vacant, use the axial edge from that neighbor at $h$, unless this is its own head. This unused direction in $L$ receives at most two requests by separation. Only the third neighbor could itself have taken this head. In that event go on to inspect the other two.

\step{A tail erased by trimming}
If a neighbor is present at $t$ but erased, use the bond remainder $\rho_{xy}$ between the requesting column and that neighbor. Say $t=h+1$. Both columns contain $h$ as an interior height. The neighboring column ends at $t$, while the requesting column skips $t$ and extends higher. For two such columns \eqref{trim} gives $\rho_{xy}=4-2k$, where $k$ counts common occupied heights erased on either side. The only possible such heights are the larger minimum and the smaller maximum. Here the latter is missing on one side. Each missing endpoint can pay separately. The bond and sign recover the endpoint, the skipping column and the source height, so no endpoint is used twice. The lower case reverses the sign.

\step{Surviving neighbors}
We are left with two surviving tails, and a third position occupied by a surviving tail or by an axial head. In the receiving sheet put the arriving head at $0$, the two tails at $A=(0,1)$ and $E=(1,0)$ and the third position at $W=(-1,0)$, interchanging the two tails if needed. Neither $0$ nor $W$ can have a planar owner.

\sidefig[.38]{protected}{The two candidate payments at the receiving sheet. If both gold edges are hit, both dashed approaches must be straight. The intersection of the selected lines is then strictly above and to the right of $0$.}

Take an unhit edge from $A$ or $E$ into $0$ if available. Otherwise neither hit can be a return, for lack of a planar owner. A side hit from $A$ would require a preceding arrow into $W$ or $E$. Thus a straight ray travels down to $0$ and the selected row is above it. A side hit from $E$ must now come from above, requiring an arrow into $A$. This too is impossible, so a straight ray travels left to $0$.

Both hits are single since neither edge allows a side stop. At least one is outer, for two inner rays would have the arrows at $A,E$ pointing to the same site $(1,1)$. Take its reserved unit. These payments end at the axial head, uniquely identifying the requesting tail, whereas the earlier unhit payment into $c$ ended at a planar head. This proves simultaneous availability of all units.
\end{proof}

\subsection{The two ends of a slab}
The ray proof also gives a bound using full physical planes, with no trimming. In each plane let $n$ count transverse rods and let $r,s$ be the largest numbers on any one row and any one column, respectively.

\begin{corollary}\label{slab}
For two distinct planes with combined transverse count $A$,
\begin{equation}\label{slabineq}
 D\ge 2A+4\sum_{\rm ends}\max(r,s)+3\sum_{\rm strictly\ between}(r+s).
\end{equation}
For one plane, $D\ge4n+4\max(r,s)$.
\end{corollary}
\begin{proof}
At each end send both tail-to-head arrows of every transverse rod axially away from the slab. Again take the first failed translate and use the three stops of \fig{stop}. The starting pairs on one end are disjoint, so their pairs of axial lines are disjoint. Each stop is an unused edge sourced strictly outside the slab or an axial edge pointing out from the endpoint plane. The two ends thus give $2A$ distinct unused edges.

\sidefig[.39]{slab}{Side view. Each endpoint sends two arrows outward per rod. These payments are separate from all planar stops and all axial transfers originating strictly inside.}

On full planes use one maximal family at each end and both families strictly inside. The paired-ray proof now counts actual unused planar edges. A single family creates no requests, so a request can start only strictly inside, its axial head stays in the closed slab and no erased-tail case arises. The other payments work unchanged, with no outward axial edge used at an endpoint. Divide the count by two to obtain \eqref{slabineq}. For one plane send all arrows outward on both sides and use one planar family.
\end{proof}
\section{Rod counts in three directions}\label{depth}
Use all the tight rods of the packing. Let $T_i$ count the rods parallel to axis $i$. Their lines are indexed by two internal coordinates on the other axes $j,k$. Make a matrix with those coordinates as row and column labels, putting the number of rods on each line in its cell. Its entries are at most
\[
                         r_i=\floor{(H_i+2)/4}
\]
by disjointness, as in \fig{rods}. Rather than storing these three matrices, we will keep just the sums and support sizes of their row and column maxima.

\subsection{Six sums and six widths}
For $i\ne j$, the $j$-\emph{depth} in a plane normal to $i$ is the largest number of $j$-rods on one line in that plane, zero if there are none. Write
\[
 X_{ij}=\text{sum of these depths},\qquad
 a_{ij}=\text{number of positive depths}.
\]
The first index is the normal, the second the rod direction. For example, the two sides of the matrix of $0$-rods are $(X_{10},a_{10})$ and $(X_{20},a_{20})$. In contrast, the two families in a view normal to $0$ use $X_{01}$ and $X_{02}$. This distinction will matter in making estimates across views.

Fix normal $i$ and write $(X,a)=(X_{ij},a_{ij})$, $(Y,b)=(X_{ik},a_{ik})$. Call a plane a \emph{common double} if both depths are at least two, and let $s$ count such planes. We have
\begin{align}
 4\max(X,Y)&\le J_i,\qquad
 3(X+Y)+\max(a,b)-s\le J_i,\label{cost}\\
 s&\le\min(X-a,Y-b),\qquad
 \tfrac52(X+Y)+a+b\le J_i.\label{cost2}
\end{align}
Use Proposition~\ref{paired} on one family at a time for the first bound. For both families, depths $p,q$ with truncations $p'=\mu(p)$, $q'=\mu(q)$ contribute at least
\[
                       3(p+q)+p'+q'-p'q'
\]
to the summed bound on $J_i$. Twice the difference from \eqref{pairedineq} in favor of that proposition is $(2-q')(p-p')+(2-p')(q-q')\ge0$. The correction contributes at least one on each nonempty plane except a common double. The display also dominates $\frac52(p+q)+\one_{p>0}+\one_{q>0}$, by the three possibilities $0,1,2$ for each truncation. Finally each common double needs a unit beyond the first on both sides.

\subsection{How much can a matrix hold?}
For a side $(X,a)$ and positive integer rank $l$, define
\[
        b_l(X,a)=\min\{a,(X-(l-1)a)_+\},\qquad
        A_r((X,a),(Y,b))=\sum_{l=1}^r b_l(X,a)b_l(Y,b).
\]
These are the entries and dot product of two lists obtained by filling the earliest ranks to capacity first. Thus $(13,7)$ and $(12,7)$ yield lists $(7,6,0,\ldots)$ and $(7,5,0,\ldots)$, with dot product $79$ through rank two or higher. Set
\begin{equation}\label{capacity}
 m_i=A_{r_i}\big((X_{ji},a_{ji}),(X_{ki},a_{ki})\big),\qquad
 m=\sum_i m_i .
\end{equation}

\begin{lemma}\label{matrix}
One has $T_i\le m_i$ and $t\le T\le m$. The capacity $A_r$ is nondecreasing in all four side parameters. For actual sides, each empty cell at the intersection of a positive row and positive column reduces the bound by one.
\end{lemma}
\begin{proof}
Use generic sides $(X,a),(Y,b)$ for rows and columns. A row of maximum $p$ has allowance $\min(Y,bp)$, the sum of the first $p$ entries of the filled column list. Its population cannot exceed that allowance. Summing allowances uses rank $l$ as often as there are rows of maximum at least $l$. Those counts sum to $X$ and are bounded by $a$. Their dot product with a nonincreasing list is maximized by filling the earliest ranks first. This proves the bound on allowances. The same reasoning with totals bounded above instead of fixed proves monotonicity, even if a cap exceeds what fits in $r$ ranks.

For the loss statement, let $u_l,v_l$ count actual rows and columns with maximum at least $l$. There are at most $u_lv_l$ entries reaching rank $l$. Summing these products and filling first one list and then the other gives
$\sum_{l=1}^{r_i}u_lv_l\le m_i$. For $z$ empty intersections of positive rows and columns the first rank has only $u_1v_1-z$ entries. Thus $T_i\le\sum_l u_lv_l-z\le m_i-z$.
\end{proof}

\subsection{Exposure at the faces}
Count an incidence for every rod parallel to a face and one plane inward from it. Let $E$ be the total, with multiplicity, including both opposite faces if $h_i=1$.

\begin{lemma}\label{faces}
The incidence count satisfies $2E+8\le D$.
\end{lemma}
\begin{proof}
Let $u$ point one step inward, $q$ be one rod tail, $p=q-u$ its backing tail on the face, $q+n$ its head and $r=p+n$. The tail $p$ belongs to no tight rod. Its outward neighbor is missing, and a normal rod there would require $q$ as partner. Nor can $p$ back a second incidence on another face. For perpendicular inward normals $u,v$, the degree-five tails $p+u,p+v$ would each have their only vacancy outward through the other face and require the same partner $p+u+v$. On the same face $p$ already determines $q$. Thus the $2E$ backing tails are distinct.

\sidefig[.35]{rank}{If $r$ is vacant, $p$ has at least two vacancies, including its outward neighbor, so it has an unused edge. If $r$ is occupied, use the edge from $r$ to $q+n$, already owned by $q$.}

Make the payments in \fig{rank}. A payment from an occupied $r$ determines $q$ by ownership, and $p$ by translation. Such an $r$ cannot itself be a backing tail. On the given face $r+u$ is a head. On a face perpendicular to both $u,n$, the tail $q$ would lack a transverse neighbor. On a face normal to $n$ the inward neighbor of $r$ would be $p$, outside all tight rods. Hence all payments are distinct.

Now choose a maximizing tail for each signed sum of the three coordinates. All degrees are at least two. A chosen degree-three tail has one inward neighbor on each axis and determines its sign. It has two unused edges and can pay at most one as $p$. It cannot be $r$, which lacks neighbors in both directions along $u$. A chosen degree-two tail has neighbors on two different axes and represents at most two signs. It has three unused edges and pays at most one, since as $r$ only the axis with no neighbors is available, and the face fixes the sign. The unpaid balance covers all eight choices.
\end{proof}

Put $R_*=\floor{(D-8)/2}$. On a side $(X,a)$ with normal $i$, deleting labels adjacent to the two faces leaves caps
\begin{equation}\label{crop}
             a'=\min(a,(h_i-2)_+),\qquad X'=X-a+a'.
\end{equation}
Every lost positive label removes at least one depth unit. For matrix $i$ write $m_i^L,m_i^R,m_i^{LR}$ for \eqref{capacity} with the first, second or both sides replaced by these caps, respectively. A rod counted separately in two single deletions loses at most one appearance per incidence. Under joint deletion it is lost only if incident. Thus
\begin{equation}\label{facechecks}
        \sum_i(m_i^L+m_i^R)\ge2t-R_*,\qquad
        \sum_i m_i^{LR}\ge t-R_* .
\end{equation}
We apply the two comparisons separately.

\subsection{Bounds from intervals of planes}
For planes normal to $i$ use the \emph{opposite} sides
$(U,a)=(X_{kj},a_{kj})$ and $(V,b)=(X_{jk},a_{jk})$ of the two transverse matrices. Here $U,V$ are numbers. For a plane of depths $p,q$ its transverse population $n$ is bounded by its row allowances,
\begin{equation}\label{allow}
                   n\le L(p,q):=\min(U,ap)+\min(V,bq).
\end{equation}
These allowances sum to at most $m_j+m_k$ by Lemma~\ref{matrix}. Put $P=\max(a,b)$ and $K=a+b$. If $P=0$ set all $M_l=0$. Otherwise $n\le K\max(p,q)$ and $n\le P(p+q)$. Define
\begin{align}
 M_0&=0,\qquad M_1=\min\{U+V,\floor{D/(4+4/K)}\},\notag\\
 M_{l+2}&=M_l+\min\{2(U+V),\floor{(D-3M_l/P)/(2+4/K)}\}.\label{peel}
\end{align}
Then $M_l$ bounds the total transverse count of any $l$ consecutive planes. For $l=1$ this is Corollary~\ref{slab}. For the induction remove the two ends. If the interior count is $w$ and the two ends have total $A$, \eqref{slabineq} gives
\[
                 (2+4/K)A+3w/P\le D,\qquad A\le2(U+V).
\]
Substitute $M_l$ for $w$ in the bound for $w+A$. This is safe even with the floor because $3/P\le2+4/K$ and $w$ is an integer. Both initial values are at most $DP/3$. Since $2+4/K\ge 3/P$, the increment at $M_l\le DP/3$ lies between zero and $DP/3-M_l$, proving the same bound at $l+2$. It is also valid with upper caps for the four parameters, by the same argument with the relaxed allowances.

Use a superscript to show which normal is used in \eqref{peel}. We require
\begin{equation}\label{Mtests}
 M_{h_i}^{(i)}+m_i\ge t,\qquad
 \sum_i M_{h_i}^{(i)}\ge2t,\qquad
 \sum_i M_{(h_i-2)_+}^{(i)}\ge2t-R_* .
\end{equation}
Every rod is transverse in two views. In the last count deleting the two end labels loses at most one appearance per incidence.

Finally \eqref{cost} forces at least
\begin{equation}\label{g}
             g=(3(X_{ij}+X_{ik})+\max(a_{ij},a_{ik})-J_i)_+
\end{equation}
common doubles. For $g\ge2$ use the two extreme common doubles as ends. Their combined allowance is at least $2L(2,2)$. The total shortfall from all allowances of this view is at most $m_j+m_k-T_j-T_k\le m-t$. Between these ends at least $g-2$ planes have both depths at least two. Hence \eqref{slabineq} requires
\begin{equation}\label{double}
              D\ge16+12(g-2)+2\bigl[2L(2,2)-(m-t)\bigr].
\end{equation}
\section{The search from 201 to 39,999}\label{middle}
We will enumerate the six pairs $(X_{ij},a_{ij})$ together with the box and the deficit. Call this data a \emph{profile}. A profile need only pass the stated necessary tests. In particular no geometric realization is assumed.

\subsection{Very short sides}
When $H_0\le5$ put $A=H_1H_2$ and $s=(t-m_1-m_2)_+$. At least $s$ rods along the short axis must use distinct columns. Each is a run of exactly two. None of these columns is flanked, since two runs of lengths two and three with a separating vacancy need six positions. In the notation of \sect{columns} for normal $0$, we therefore require
\begin{align}
 f+s\le v\le A,\qquad
 f+\gamma(f)+2c(v-f)&\le 2D-6(H_1+H_2),\label{short1}\\
 N&\le A+v+h_0f+(h_0-1)J_0 .\label{short2}
\end{align}
Indeed, the right side of \eqref{flank} is $q+2J=D-p-\delta+J$. Apply \eqref{foot} and \eqref{Ji}. Counting up to two tails per column gives at most $A+v$. Each flanked column adds at most $h_0$. An unflanked column with more than two tails needs a gap and adds at most $H_0-3$. There are at most $J_0$ gaps by \eqref{sheetcost}.

For a simple implementation try $0\le f\le A-s$. Write
$P=2D-6(H_1+H_2)-f-\gamma(f)$. Require $P\ge2c(s)$ and test \eqref{short2} using
$v=\min(A,f+\floor{P^2/16})$. This upper bound follows from $4\sqrt{v-f}\le P$ and can relax \eqref{short1} when $P$ is odd. One successful $f$ suffices to retain the record.

\subsection{Enumeration and safe pruning}
Use two intervals, $201$--$1\,575$ and $1\,576$--$39\,999$. Within each, group \emph{all} scores \eqref{scores} by $D$ and use the least $N$ in the group for the following steps. The volume and rod requirements are then weakest. The box, capacities and all upper budgets at a fixed profile depend only on $D$ and the dimensions or profile. This convention covers larger members of the group without claiming that they admit smaller packings.

\begin{enumerate}
\item Enumerate $1\le h_0\le h_1\le h_2$ with $4(h_1+h_2)+20\le D$. Require \eqref{volume} with the demand \eqref{t}. In this range $N/2>D$ by \eqref{round}.
\item Take each $X_{ij}$ from zero to $\floor{J_i/4}$. On normal $i$ write $X,Y$ for the two sums and set $z=J_i-3(X+Y)$. Require $z\ge0$. The width cap for $X$ is
\begin{equation}\label{cap}
 a^*=\min\{h_i,X,\floor{(z+X)/2},z+\floor{Y/2}\},
\end{equation}
and symmetrically for $Y$. Indeed $a\le z+s$ by \eqref{cost} and $s\le X-a$ and $2s\le Y$.
\item With these caps for widths, require $m\ge t$, \eqref{Mtests} and the short-side test when applicable. Also require \eqref{facechecks}, reducing the width cap to at most $(h_i-2)_+$ on cropped sides but retaining the full sum for this preliminary test.
\item Try all integer widths $0\le a_{ij}\le a^*_{ij}$, positive exactly for positive sums, with $X_{ij}\le r_j a_{ij}$. Require $g\le\min(X-a,Y-b)$ in each view, with $g$ from \eqref{g}. Recompute \eqref{capacity} and \eqref{facechecks} with the actual widths and \eqref{crop}, requiring $m\ge t$. These are the profiles before \eqref{double}. Now apply \eqref{double} on each normal separately.
\end{enumerate}

To skip ranges of sums, bisect an integer interval and visit both halves unless an upper bound already fails. In a rectangle of sums take $X_0,Y_0$ at the lower endpoints and use $z_0=J_i-3(X_0+Y_0)$. If $z_0<0$ discard it. Bound $X$ by $\widehat X=\min(X_{\max},X_0+\floor{z_0/3})$. In \eqref{cap} use $\widehat X$ for the second term and lower endpoints with $z_0$ for the last two. Both $z+X$ and $z+\floor{Y/2}$ are nonincreasing in the two sums. Thus these caps and the corresponding ones for $Y$ dominate every admissible choice. The preliminary tests in step 3 remain necessary with these larger caps. In particular the minimum required number $s$ of short rods can only decrease.

\begin{table}[htbp]\centering\small
\caption{Counts at the group minima. A box includes its group. The sums column counts tuples passing the preliminary tests. The last two columns count profiles before and after \eqref{double}.}\label{counts}
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Range & Scores & Groups & Boxes & Sums & Before & After\\\midrule
201--1,575 &762&112&135,412&35,715&74,100&74,091\\
1,576--39,999 &19,664&679&149,485,043&0&0&0\\\bottomrule
\end{tabular}
\end{table}

For example, one profile with $N=651$, $D=147$ and box $9\times10\times10$ has the following sides, with indices cyclic.
\[
\begin{array}{c|cc}
 i &(X_{i,i+1},a_{i,i+1})&(X_{i,i+2},a_{i,i+2})\\\hline
 0 &(13,7)&(7,7)\\
 1 &(8,8)&(13,8)\\
 2 &(11,6)&(12,7)
\end{array}
\]
Here $m=t=208$. On normal 2 we have $J_2=71$, $g=5$, $L(2,2)=26$, so \eqref{double} would give $147\ge16+36+104$. Eight profiles at 651 and one at 725 fail this test.

\subsection{Crossings in a narrow plane}
A rod occupies a four-site \emph{window}, including its heads. Label coordinates in a plane by $1,\ldots,A$ and $1,\ldots,B$, allowing a head one step beyond either end. An internal line is active if it carries a rod along it.

\begin{lemma}\label{crossing}
In an $A\times B$ plane with $3\le A\le7$ and $B\ge\max(6,A)$, at least $\min(A-2,8-A)$ of the $A+B-4$ internal rows and columns are inactive.
\end{lemma}
\begin{proof}
Consider the internal columns $2\le u\le A-1$ satisfying $A-3\le u\le4$. They number exactly $\min(A-2,8-A)$. A vertical rod tail in one of these columns rules out a horizontal rod on its row. A horizontal window must avoid that tail. If it used an adjacent site on this row as its closest site, that site would be a head next to the vertical tail, which needs a tail there. The remaining intervals $[0,u-2]$ and $[u+2,A+1]$ each have at most three sites.

For each active column among those considered choose one vertical rod. We must find at least as many inactive internal rows. Each chosen pair of tails meets an internal row. If two pairs together meet only one, then after reflection they both occupy rows 1 and 2. This case occurs only for $4\le A\le6$. Their heads at row 3 block every horizontal window there. Indeed a four-site interval in $[0,A+1]$ contains at least one of the two chosen columns, since both are in $[A-3,4]$ and they are distinct.

Only $A=5$ with all three columns active remains. The window in column 3 rules out a horizontal rod in every internal row it meets, as all horizontal windows contain column 3. If it blocks fewer than three such rows, its tails must be at 1 and 2 up to reflection. To avoid a third blocked row the other two pairs must avoid rows $4,\ldots,B-1$. They must avoid row 3 as well, since its central head cannot be next to a transverse tail. Thus all three heads occur in row 3. Every horizontal rod on row 4 would have an internal tail missing its backing in row 3. This supplies the third inactive row.
\end{proof}

Apply the lemma on normals $i=1,2$ when $H_0\le7$ and $H_1\ge6$, taking $A=H_0$, $B=H_{3-i}$. For the remaining indices $j,k$, at least $(a_{ij}+a_{ik}-h_i)_+$ planes carry both families. Each offers $a_{kj}+a_{jk}$ candidate lines, one per intersection of two positive labels in the appropriate matrix. At most $B-2+\max(0,2A-10)$ can be active by Lemma~\ref{crossing}. By Lemma~\ref{matrix} we must have
\begin{equation}\label{lost}
 (a_{ij}+a_{ik}-h_i)_+
 \bigl(a_{kj}+a_{jk}-(B-2)-\max(0,2A-10)\bigr)_+\le m-t.
\end{equation}
The planes for one normal are disjoint. We do not add losses from different normals. This excludes 40,400 profiles.

\subsection{Eight sites and the remaining local tests}
Six remaining profiles have a useful special form.
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}\toprule
Group minimum & $D$ & Box & Profiles & $m$ & $t$\\\midrule
267&95&$7\times8\times8$&5&65&64\\
291&99&$8\times8\times8$&1&75&72\\\bottomrule
\end{tabular}
\end{center}
For each, the first products $a_{ji}a_{ki}$ sum to $m$, so each candidate line carries at most one rod. Indeed on each matrix at least one side has no rank beyond the first, since $r_i\ge2$. On every normal of length eight both sides are $(5,5)$, and $J_i=35$. Both depths on any plane are zero or one. Proposition~\ref{paired} requires $40$ less the number of planes shared by the two supports, so all five active labels coincide.

Choose two of these common labels meeting every four-site window on $0,\ldots,9$. Use $\{3,6\}$ unless 3 is missing, in which case use $\{2,6\}$, or 6 is missing, in which case use $\{3,7\}$. Each choice works by checking the two ends and the gap. On the length-seven normal the widths sum to eight, leaving at least six memberships outside label 4. Choose a label from each of $\{2,3\},\{5,6\}$ maximizing memberships within its pair. The two labels have at least three memberships together, and meet every window on $0,\ldots,8$.

\sidefig[.29]{eight}{The product of the three selected pairs gives eight sites. Each drawn segment represents a candidate line in the cube. Its two displayed sites need not be consecutive. A rod on that line must use at least one of them.}

In the cube the product meets twelve candidate lines. In the shorter box it meets four short lines and at least $2\cdot3$ longer lines, since each selected membership on the short axis combines with both selected labels on a long axis. At most eight of these lines can carry rods, by disjointness even at heads. This loses at least four or two places, respectively, more than $m-t$ in either box.

There remain $74\,091-40\,400-6=33\,685$ profiles, occupying 114 distinct pairs of a deficit group and a shape. Restore \emph{every} original score in each such group with that shape, recomputing its own $d$ and $t$. This gives 850 records in 32 shapes. All satisfy the strict integer contradiction \eqref{dual}. Thus a least failure must have $N\ge40\,000$.
\clearpage
\section{The infinite range}\label{asym}
Assume henceforth $N\ge40\,000$. The argument from here on uses no search. We first show that no projection can have nearly $N/2$ columns containing two or more tails. This controls the first rank of a rod matrix. We then bound a single family of rods, the sum of two families and finally all three.

\subsection{All gap boundaries in one view}
Fix a view, with the notation of \sect{columns}. For $|z-t|=1$ let
\[
           Q_{zt}=\{a:z\in I_a,\ t\notin H_a\}.
\]
A member is a trimmed tail at height $z$ with a physical vacancy at height $t$ in its column. We include both assigned and unused axial directions.

\begin{lemma}\label{gaps}
The sum of the perimeters satisfies
\begin{equation}\label{gapbound}
           \sum_{z,t}p(Q_{zt})\le2q_*+2L+\rho/2\le2J .
\end{equation}
\end{lemma}
\begin{proof}
Take a perimeter edge from $a\in Q_{zt}$ to $b\notin Q_{zt}$. There are three possibilities.
\begin{enumerate}
\item If $z\notin I_b$, use the sheet crossing $a\to b$ at $z$.
\item Otherwise $t\in H_b$. If $t\in I_b$, use the sheet crossing $b\to a$ at $t$.
\item Otherwise $z$ is interior on both sides and $t$ is an erased extreme on just one side. Use the bond remainder.
\end{enumerate}
A fixed crossing $a\to b$ at $z$ has at most two claims. For each $r=z\pm1$ the first rule would need $r\notin H_a$ for label $(z,r)$ at $a$, and the second would need $r\in I_a$ for label $(r,z)$ at $b$. These exclude one another. Crossings counted by $q_*$ can therefore pay.

If the crossing is instead a planar assignment, charge the unused axial direction represented by the original membership. Under the first rule its source already has a planar head. Under the second its vacancy already has a planar owner. A fixed unused axial direction receives at most one claim of each type, by uniqueness of its source's assignment and of its destination's owner.

For the last rule, the intersection of the two columns' height intervals has endpoints strictly below and above $z$. Only these endpoints can be common occupied heights erased in either column. If $k$ of them are common, $\rho_{ab}/2=2-k$ by \eqref{trim}. The erased $t$ must be one of the endpoints, since it is adjacent to $z$ and the other column extends at least that far. It is occupied on just one side. The endpoint thus identifies the orientation and $z$, so the $2-k$ remaining endpoints suffice.
\end{proof}

\begin{proposition}\label{projection}
In every view $v=|V|<0.45N$.
\end{proposition}
\begin{proof}
Suppose $v\ge0.45N$. Put
\[
       a=\sqrt v>134,\qquad C=D-8a,\qquad w=N-2v=\delta+\sum_z|X_z|.
\]
Then $\delta+J\le C$ by \eqref{planar}. Write $h,s$ for the numbers of sheets of size at least two and exactly one. By Corollary~\ref{view} and \eqref{corners}, $h\ge1$ and $4h+3s\le J$.

First $w>2a$. Otherwise let $m\le l$ be the counts of occupied rows and columns of $V$ in increasing order. Then $l\ge a$ and $\ceil{N/2}\le v+l\le(m+1)l$. Hence both layer costs $c$ in $B(N)$ are at most $m+l+1$ by the arithmetic-geometric mean inequality. This gives $\psi(N)\le4(m+l)+5$, while the two footprints and $J$ give $D\ge4(m+l)+4$, contradicting $D\le\psi(N)-2$.

We next bound $w$ from above. Let $A=\sum_{z,t}|Q_{zt}|$. From \eqref{planar} and Lemma~\ref{gaps},
\[
               16A\le\sum_{z,t}p(Q_{zt})^2\le4J^2.
\]
Every trimmed tail missed by this count has tails immediately above and below. There are at most $f$ such tails on each nonsingleton sheet. To bound $f$, use \eqref{flank} and $p\ge4a$ to get
\[
 f+4\sqrt{v-f}\le q+2J\le4a+C+J,\qquad
 (1-4/a)f\le C+J,
\]
since $a-\sqrt{v-f}\le f/a$. Consequently, using $\delta+s\le C$ and $J\le C$,
\begin{equation}\label{w}
 2a<w\le\delta+A+fh+s
 \le C+\frac{J^2}4+\frac{J(C+J)}{4(1-4/a)}
 \le C+0.8C^2.
\end{equation}

All terminating decimals here denote exact rationals. By \eqref{round},
$D<\sqrt{32N}+3$ and $C/a<\sqrt{32/0.45}-8+3/134<0.46$.
Squaring $D-3<\sqrt{32N}$ (both sides positive) and using $N=2a^2+w$ gives
\[
       16a(C-3)+(C-3)^2<32w,\qquad
       24.6C^2+(38-16a)C+48a-9>0
\]
by \eqref{w}. The convex quadratic in $C$ is negative at $6$ and at $0.46a$ for $a\ge134$. At the first endpoint it is $1104.6-48a$, and at the second it is $-2.15464a^2+65.48a-9$. Thus $C<6$ and \eqref{w} gives $2a<w<35$, impossible.
\end{proof}

\subsection{No direction can contain nearly all the rods}
Let $\lambda=\sqrt{2N}$. The bounds already proved give
\begin{equation}\label{density}
 D<4\lambda+3,\qquad T\ge N/2-D>33N/70 .
\end{equation}
Indeed $\sqrt{32N}+3<N/35$ at $40\,000$ and the ratio of the left side to $N$ decreases.

\begin{proposition}\label{bigfamily}
For every axis $i$, one has $T_i<0.42N$.
\end{proposition}
\begin{proof}
Suppose otherwise. Fix that axis and put
\[
 P=T_i/\lambda^2\ge0.21,\quad R=(T-T_i)/\lambda^2,\quad P+R>33/140 .
\]
For the two sides of the $i$-matrix use normalized widths and depths
\[
 a=a_{ji}/\lambda,\quad b=a_{ki}/\lambda,\quad
 X=X_{ji}/\lambda,\quad \bar X=X_{ki}/\lambda,\quad
 Y=X_{jk}/\lambda,\quad \bar Y=X_{kj}/\lambda.
\]
Set $r=(a+b)/2$, $u=1-2r$ and $x=h_i/\lambda$. Since $T_i>0$, both widths are positive. Each row offers at most $b\lambda$ lines. Also $h_k\ge b\lambda$, so \eqref{Ji} and \eqref{cost} give
\[
 P\le bX,\quad X\le1-x-b,\qquad
 P\le a\bar X,\quad \bar X\le1-x-a.
\]
Averaging and using $X\ge a$ gives
\begin{equation}\label{big}
 P\le r(1-x-r),\qquad
 0.30\le r\le0.50,\qquad 0\le x\le u,\qquad x\le1-2\sqrt{0.21}<0.084.
\end{equation}
For the first rank there are at most $ab\lambda^2$ possible lines, and by Proposition~\ref{projection} fewer than $0.45N$ occupied lines carrying rods. The normalized sums beyond rank one are $X-a,\bar X-b$, each at most $u-x$. The sum of their rank products is bounded by the product of the sums. Thus
\begin{equation}\label{twoP}
                       P\le \min(r^2,0.225)+(u-x)^2 .
\end{equation}

For the two smaller families, on normal $j$ use $s\le\lambda(X-a)$ in \eqref{cost}. This gives
\[
                  3Y+2X+2a\le4(1-x-b).
\]
Interchange $j,k$ for the barred inequality. Now $T_k/\lambda^2\le xY$ and $T_j/\lambda^2\le x\bar Y$, since each of the relevant rows has only $h_i$ positions. Adding and using $X+\bar X\ge P(1/a+1/b)\ge2P/r$ gives
\begin{equation}\label{PR}
                 P+R\le P+\tfrac43 x(2-2x-3r-P/r).
\end{equation}
By \eqref{big}, $4x<3r$, so we can increase $P$ on the right to either upper bound.

\begin{enumerate}
\item For $0.30\le r\le0.36$, substitute $r(1-x-r)$ and complete the square in $x$ to obtain
\[
 P+R\le r(1-r)+x(4u/3-r)-4x^2/3
       \le r(1-r)+(4-11r)^2/48 .
\]
The last quadratic is convex in $r$ and is below $0.231$ at both ends.
\item For $0.36\le r\le0.47$, substitute $r^2+(u-x)^2$ and drop the negative term containing $(u-x)^2$ inside the parentheses of \eqref{PR}. Then
\[
 P+R\le r^2+(u-x)^2+\tfrac83 x(u-x)\le r^2+\tfrac{16}{15}u^2 .
\]
The last step maximizes in $x$ at $u/5$. This convex quadratic in $r$ is below $0.225$ at both ends.
\item For $0.47\le r\le0.50$, use $u\le0.06$ and $r+P/r\ge2\sqrt{0.21}>0.916$. Equations \eqref{twoP} and \eqref{PR} yield
\[
 P+R\le0.225+0.06^2+\tfrac43 x(0.144-2x)
       \le0.225+0.06^2+0.144^2/6<0.233 .
\]
\end{enumerate}
All three bounds contradict $P+R>33/140$.
\end{proof}

\subsection{Combining the three directions}
Since $T_j\le h_kX_{ij}$, equations \eqref{Ji} and \eqref{cost} give
\begin{equation}\label{twofamilies}
 D-16\ge4(h_j+h_k)+3(T_j/h_k+T_k/h_j)
             \ge4\sqrt3\,(\sqrt{T_j}+\sqrt{T_k}).
\end{equation}
For all three directions, sum the last bound of \eqref{cost2} over normals. The footprint terms $8\sum_i h_i$ are at least $4\sum_{i\ne j}a_{ij}$. Regroup by rod direction $i$, writing $(X,a),(Y,b)$ for the two unnormalized sides of that matrix. Since $T_i\le Xb,Ya$, pairing $X$ with $b$ and $Y$ with $a$ gives
\begin{equation}\label{threefamilies}
 3(D-16)\ge\sum_i\bigl[\tfrac52(X+Y)+5(a+b)\bigr]
              \ge10\sqrt2\sum_i\sqrt{T_i}.
\end{equation}

\begin{proof}[Conclusion of the bilayer theorem]
Set $s=\sqrt N\ge200$. We have $(D-16)/\sqrt T<8.143$. Indeed $D<5.6569s+3$, and the polynomial
\[
 (8.143)^2(s^2/2-5.6569s-3)-(5.6569s-13)^2
\]
exceeds $(s-200)^2+233(s-200)+176$ by expansion in powers of $s-200$. The claim follows from $T\ge s^2/2-D$. Order the three values $1000\sqrt{T_i/T}$ as $u\ge v'\ge w'\ge0$. Proposition~\ref{bigfamily}, \eqref{twofamilies} and \eqref{threefamilies} give
\[
 u\le944,\qquad u+v'\le1176,\qquad u+v'+w'\le1728 .
\]
The bounds round up $1000\sqrt{0.42\cdot70/33}$, $8143/(4\sqrt3)$ and $3\cdot8143/(10\sqrt2)$, respectively.

For fixed $u,v'$ maximize the squared norm by setting $w'=\min(v',1728-u-v')$. On each of the two resulting polygons it is convex, so is bounded by its maximum at a vertex.

\begin{figure}[htbp]\centering
\begin{minipage}{.60\linewidth}\centering\diagrampolygon\end{minipage}\hfill
\begin{minipage}{.39\linewidth}\centering\small
\begin{tabular}{@{}rrr@{}}\toprule
$u$ & $v'$ & Squared norm\\\midrule
0 &0&0\\
944&0&891,136\\
944&232&998,784\\
624&552&998,784\\
576&576&995,328\\
588&588&996,192\\\bottomrule
\end{tabular}
\end{minipage}
\caption{The gold segment is $u+2v'=1728$. At the six vertices shown, only $(588,588)$ gives $w'<v'$, with $w'=552$.}
\label{fig:polygon}
\end{figure}

The largest squared norm in \fig{polygon} is $998\,784$, whereas by construction the squared norm equals $1\,000\,000$. This final contradiction excludes the infinite range. Together with the finite exclusions and the attaining construction it proves the theorem for every $N$.
\end{proof}
\appendix
\clearpage
\section{Reproducing the finite proof}\label{verify}
The \href{https://github.com/SerafimBatzoglou/bipole-packing/releases/tag/v1.0.0}{public release v1.0.0} contains the programs, Lean sources, proof terms and checker records. Download \texttt{bilayer-companion.zip} from that release or check out tag \texttt{v1.0.0} at \url{https://github.com/SerafimBatzoglou/bipole-packing}. Run the commands below in the \texttt{proof} directory.

\step{Full replay}
Use Python with assertions enabled, NumPy, SciPy and a C++17 compiler available as \texttt{c++}. The reference run used Python 3.13.3, NumPy 2.5.5, SciPy 1.18.1 and Apple Clang 21.0.0. After installing the dependencies listed in \texttt{requirements.txt}, run \texttt{sh verify.sh}. The script verifies the checksums of the supplied sources, runs the tests sequentially and leaves the logs in a new directory. The README gives setup and build commands. For a direct replay of the finite part alone, use
\begin{quote}\small
\begin{verbatim}
python3 -B check_prefix.py
c++ -O3 -std=c++17 check_large.cpp -o first
c++ -O3 -std=c++17 audit_large.cpp -o second
./first > first.log
./second > second.log
python3 -B review_large.py first.log second.log
\end{verbatim}
\end{quote}
All commands must succeed. In particular, running the last script \emph{without} its two arguments only performs supplementary checks.

\step{What to compare}
The small driver compares two planar recurrences. One stores waiting tails, the other commits in advance to matching edges extending right or down. The 42 boards yield 22,661 identical entries. Two searches then agree on all 38 surviving records, including the three minimum run counts and the slack in \eqref{runs}.

In the larger search the first traversal fixes each box, bisects depth intervals and enumerates widths by rod direction. The second uses deficits of the correct parity between $\psi(N-1)-1$ and $\psi(N)-2$, scans populations in reverse and first subdivides the physical side lengths. Within a range of boxes it uses the largest lengths for capacities, ranks and plane counts and the smallest for the demand and the footprint costs. The volume available in \eqref{volume} increases in each length. One can pad shorter slabs by empty planes for \eqref{peel}. The second traversal lists widths by normal and tests the slab recurrence by cross multiplication. It uses the rounded perimeter directly in \eqref{short1}.

Both recover Table~\ref{counts}, with individual box counts supplied only by the first. Lines beginning with \texttt{profile} or \texttt{next} give the data before and after \eqref{double}. The 17 integers are the group minimum, deficit, three physical lengths and six pairs $(X_{ij},a_{ij})$, ordered by $j-i=1,2$ modulo three, then by $i=0,1,2$. The review script checks uniqueness, compares both lists, recomputes \eqref{double} and performs the remaining exclusions of \sect{middle}.

\step{Integer acceptance}
The only use of floating point for the finite exclusions is to find candidate multipliers for \eqref{dual}. The two evaluations in \texttt{local.py} and \texttt{audit\_local.py} must produce identical strictly positive integer differences on every record. The latter enumerates sites, edges and squares of the entire box with no reflection reduction or solver. In the reference run the smallest differences were $58\,333\,300$ for the 38 records and $48\,246\,087$ for the 850. Other multipliers can work. A solver status, a tolerance or a failed search for multipliers never counts as an exclusion.

The remaining enumerations use integer comparisons. For instance $c(k)$ is the smallest nonnegative integer with square at least $4k$. The first transfer stores contact scores in signed short integers, with at most $96$ sites and fewer than $192$ contacts. The larger enumeration uses 64-bit counters. The depth and length arithmetic is small in this range. In particular $D<1135$, $h_1+h_2\le278$ and $r_i\le70$. All local price calculations after rounding use arbitrary-precision Python integers.

\step{Additional checks of the geometry}
The following tests are useful for detecting changes to the proofs or programs. They are supplementary to the general geometric arguments.
\begin{itemize}
\item \texttt{check\_axis\_margin.py} checks the rematching and axial targets on 297 packings passing the degree and face filters. Smaller faces supply negative controls. For example a full $2\times2\times l$ box with heads pointing out along the first axis has $T=0$ and $2D-N=4l+16$ for $l\ge2$.
\item \texttt{audit\_paired\_rays.py} superposes partial planar drawings with offsets and path lengths through 14, testing both double types and the alternatives at an arriving head. \texttt{check\_paired\_rays.py} traces actual matchings, including 1,536 signed trimmed tests and 3,072 slab tests. Its 131-tail example needs a reserved unit at the receiving plane.
\item \texttt{audit\_short.py} checks short columns. \texttt{audit\_crossings.py} enumerates 337,362 vertical selections on 39 boards while relaxing conflicts among horizontal windows. It also tries all 45 relevant label pairs on the side of length seven.
\item \texttt{check\_gap\_perimeters.py} checks all 65,536 pairs of eight-level column masks and all subsets of a $2\times2\times4$ box. One cannot simply replace $2J$ in \eqref{gapbound} by $J$. A column at heights $0,1,3,5,6$ with all heads east has $D=21$, $J=13$ and four singleton gap sets of total perimeter 16.
\item \texttt{review\_large.py} also tests all 4,096 matrices of size $3\times2$ with entries from zero to three, checks the face inequality on small packings and verifies the numerical estimates of \sect{asym} using rational arithmetic.
\end{itemize}
\clearpage
\section{What Lean certifies}\label{cert}
The formal development~\cite{project} proves the same extremal theorem as \sect{start}. Its entry point is \texttt{FinalShort.lean}. In particular, the following declaration has no hypotheses.
\begin{center}\small
\texttt{Bipoles.Short.exact\_finite\_sets : Bipoles.FiniteTailSets.Exact}
\end{center}
Here a finite set of tails must admit an injective choice of adjacent heads outside the set. A contact is counted in the direction of increasing coordinate sum. Every neighboring pair has exactly one such direction. The first conjunct bounds the score of every eligible set by $B(N)$. The second supplies an attaining set with tails in $z=0,1$. The construction uses layer sizes $\floor{N/2}$ and $\ceil{N/2}$. Lean also proves the equivalent list formulation, \texttt{Bipoles.Short.exact\_short}.

\step{Correspondence}
Both proofs exclude a least failure in the same three ranges. The formal proof inherits the definitions, attainment and several geometric lemmas from the longer proof. Its dependency audit excludes the old final upper bound. A proposed local inequality can be found numerically. Its use in Lean requires a proof by exact arithmetic. The following differences matter when comparing intermediate results.

\begin{itemize}
\item \textbf{Common arguments and $N\le200$.}
Lean uses integer joining estimates in \sect{failure} and a coordinate threshold for the reassignment in \sect{rods}. The rod test in \eqref{volume} applies already at shortest side four in Lean, compared with five here. The planar comparisons and local exclusions of \sect{small} are organized in batches with different bounds. The count of 38 local records is specific to the paper's search.
\item \textbf{Paired rays.} In \sect{rays} we reserve an edge unit in advance for a possible arrival from another sheet. Lean checks availability at the shared vacancy directly. The resulting inequality is \eqref{pairedineq} in both proofs.
\item \textbf{$201\le N<40\,000$.} The paper splits the enumeration after $1\,575$. Lean treats 585 population--deficit pairs in 91 groups through $1\,250$, then covers the rest in 233 bands. Although the subdivisions differ, the 850 local records in 32 shapes in \sect{middle} agree exactly with the records required by the formal proof.
\item \textbf{$N\ge40\,000$.} For the area estimate of \sect{asym}, Lean compares two ways of counting perimeters, by actual gap labels and by ranks. It suffices that one of the totals is at most $2J$. The final inequalities use $\floor{\sqrt{2N}}$ as scale and allow $0.227$ in place of $0.225$ for the normalized first rank.
\end{itemize}

\step{Scope of the checks}
Lean 4.36.0~\cite{lean} accepted the formal proof with only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. A clean rebuild reproduced the proof export byte for byte. Three independent checkers accepted that export, namely \href{https://github.com/leanprover/con-ron/tree/cb54c9a4e5f604a678b0230f96b8358b9fd73c82}{\texttt{con-ron}} in verified mode, Lean4Lean and Nanoda. The SHA-256 digest of the uncompressed export is
\begin{center}\small
\texttt{d226f7a9ed60d2a869f0563ef7dfae6c79e3d820477aa09784ef804e399b323d}.
\end{center}
In the \texttt{proof} directory, \texttt{Lean/VERIFY.md} explains how to rebuild the proof and repeat the kernel checks. The file \texttt{CONCORDANCE.md} maps this exposition to the earlier proof and the Lean sources. The checks establish the formal theorem. The prose, diagrams and programs in Appendix~\ref{verify} require separate review.
\clearpage
\pdfbookmark[1]{References}{references}
\clearpage
\pdfbookmark[1]{Use of AI and computation}{useai}
\markboth{Use of AI and computation}{}
\section*{Use of AI and computation}
\step{Contributions}
Serafim Batzoglou has worked intermittently on the problem since 1997. He set the research goals for this project, guided the successive investigations and directed the work on simplification and verification. In the terminology of CRediT~\cite{credit}, his roles include conceptualization, investigation and supervision.

In Batzoglou's account, GPT-5.6 Sol and GPT-6 Astra obtained partial results under his direction. GPT-6.2 Astra reached the first complete proof, recorded in a 290-page manuscript. GPT-6.3 Astra substantially simplified it, leading to the 43-page reader~\cite{project}.

Codex is the AI system used for this work. Its contributions include developing proof strategies, proving lemmas, seeking counterexamples, designing and running finite searches, writing and checking the Lean formalizations, and preparing this manuscript, its diagrams and references. Batzoglou is the corresponding researcher. He understands the overall structure of the proof. His understanding and verification of the details are limited. The human responsibility for verifying the manuscript extends to every argument and reference~\cite{lms}.

\step{Recorded work}
The available Codex histories give elapsed durations for completed turns. The first row includes the original investigation, writing and verification. The last two rows cover the simplification through the first independent check of the shorter proof by \texttt{con-ron}.
\begin{center}\small
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Phase & Completed turns & Hours\\\midrule
Original project & 516 & 387.97\\
Simplification through the 43-page reader & 8 & 3.61\\
Formalization and verification of the shorter proof & 5 & 15.41\\
\bottomrule
\end{tabular*}
\end{center}
These durations include waiting for programs. They omit interrupted turns, parallel projects, the later kernel checks and preparation of this edition. They can overlap across projects. The available records do not support estimates of total inference time, GPU-hours, energy or cost.

\step{Checking the two formal proofs}
The checks of the original proof and the shorter proof used the same \texttt{con-ron} executable in verified mode. The times below are the checker's own elapsed times for parsing, installing and checking the uncompressed proof exports.
\begin{center}\small
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Proof & Export bytes & Declarations accepted & Workers & Hours\\\midrule
Original & $8\,784\,546\,381$ & $4\,716\,562$ & 3 & 36.98\\
Shorter & $424\,660\,182$ & $129\,961$ & 2 & 6.57\\
\bottomrule
\end{tabular*}
\end{center}
The original export starts from four theorem statements and the shorter export from the finite-set theorem alone. The exports also differ in how finite calculations are represented. A separate clean build of the shorter proof took 2.54 hours with three workers and produced a byte-identical export. These timings describe particular runs. Adding them to the turn durations would count some time twice. The companion file \texttt{proof/effort.json} gives the unrounded totals.

\step{License}
The article and figures are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The Lean formalization and computational programs are released under the \href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License 2.0}.
\end{document}